\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[a4paper,margin=20mm,top=20mm,bottom=20mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype,enumitem}
\usepackage[hidelinks,pdfstartview=FitH,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Rejnaldo Narkaj},pdftitle={Concentration in complete eigenbases on spheres and projective spaces}}
\newtheorem{major}{Theorem}

\newtheorem{mainprop}[major]{Proposition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\cN}{\mathcal N}
\newcommand{\cW}{\mathcal W}
\newcommand{\dd}{\,d}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\eps}{\varepsilon}
\newcommand{\HP}{\mathbb{HP}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\HH}{\mathcal H}
\allowdisplaybreaks[2]
\title[Concentration in complete eigenbases]{Concentration in complete eigenbases on spheres and projective spaces}
\author{Rejnaldo Narkaj}
\date{}
\begin{document}
\begin{abstract}
On round spheres, real and complex projective spaces and the quaternionic projective line, we construct a real orthonormal basis of each Laplace eigenspace in which every vector has $L^1$ norm of order $(1+\sqrt{\lambda})^{-(d-1)/4}$. Here $d$ is the real dimension and $\lambda$ the eigenvalue. The same basis has two-sided estimates for all $1\le p\le\infty$. On Berger spheres and their free finite diagonal quotients the optimal sum of the first $N$ norms at $p=1$ has order $N^{1-(d-2)/(4d)}$, uniformly as the fibre length approaches the round value through nonround metrics. To control resonances we prove a uniform power saving for projected relations of any fixed length at least three on integral quadratic levels.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{4.5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{4.5pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{0pt plus 2pt}
\setlength{\belowdisplayshortskip}{3pt plus 2pt minus 1pt}

\section{Introduction and main results}\label{intro}
A highest weight harmonic on $S^d$, such as the normalization of $(x_1+\ii x_2)^k$, concentrates in a tube of width $k^{-1/2}$ about a great circle. Its $L^1$ norm has order $k^{-(d-1)/4}$. How many members of an orthonormal basis can concentrate to this extent? Our first result gives the full dimension in every degree. Our second shows how the answer for sums changes when a deformation splits a large eigenspace into joint eigenspaces.

Let $X$ be a closed Riemannian manifold of real dimension $d$ with probability volume. An eigenbasis $(u_j)$ is orthonormal and ordered by nondecreasing eigenvalue of the nonnegative Laplacian, including multiplicity and the constant mode. We study
\[
 b_p(X,N)=\inf_{(u_j)}\sum_{j=1}^N\|u_j\|_p\quad(1\le p\le2),
 \qquad \delta_p=1/p-1/2\quad(1\le p\le\infty).
\]
The infimum allows complex bases and arbitrary orders within ties. We construct real bases for the upper bounds. Steinerberger \cite{Stein} asked how slowly this sum can grow at $p=1$.

\subsection{Concentration in a full eigenspace}
Index distinct levels by $\kappa=0,1,\ldots$. The spherical degree is $k=\kappa$ on a round sphere and $k=2\kappa$ for the spherical lifts from $\RP^d$ and $\CP^{d/2}$.
\begin{major}\label{mainsharp}
On $S^d$ and $\RP^d$ for $d\ge2$, on $\CP^{d/2}$ for even $d\ge2$, and on $\HP^1$ for $d=4$, with their standard metrics, each level has a real orthonormal basis $\mathcal B_\kappa$ such that
\[
 \|u\|_p\asymp_{X,p}(1+\kappa)^{-(d-1)\delta_p/2}
 \quad (u\in\mathcal B_\kappa,\ 1\le p\le\infty).
\]
The same basis works for all $p$. In particular, for $1\le p\le2$,
$b_p(X,N)\asymp_{X,p} N^{1-(d-1)\delta_p/(2d)}$.
\end{major}
\begin{corollary}\label{globalpower}
For $d\ge2$ and $1\le p\le2$, the greatest $\gamma$ such that $b_p(Y,N)\ge c_{Y,p}N^\gamma$ on every smooth closed $d$-manifold $Y$ is $1-(d-1)\delta_p/(2d)$.
\end{corollary}

The mean estimate on spheres suffices for Corollary~\ref{globalpower}. To control every vector in Theorem~\ref{mainsharp}, we estimate a second moment of coherent coefficients and redistribute the cost by a real orthogonal change of basis. The notes collected in \cite{Davis} treat $S^2$ and $S^3$. Our argument uses successive branching coordinates in arbitrary fixed dimension.

Han \cite{Han} constructs bases of maximal $L^p$ growth in the two ranges separated by $p_c=2(d+1)/(d-1)$. Our profile agrees with the maximal power for $2<p\le p_c$. Above $p_c$ it is smaller, as the $L^1$ constraint forces by Lemma~\ref{critical}. See also \cite{Blair,CG} on concentration. Uniform boundedness is another extremal problem. He, Wang, Zhang and Zhu \cite{HWZZ} treat single degrees on $S^d$ for $d\ge3$. Dai and Ran \cite{DR} treat single degrees in odd dimension and degrees $k$ and $k+2$ together in even dimension. For homogeneous holomorphic polynomials and holomorphic sections see \cite{GFR,Sun,WZZ}.

\subsection{Splitting a round eigenvalue}
For $d=2n-1\ge3$, let $\Gamma$ be a finite subgroup of the diagonal torus of $\mathrm{U}(n)$ acting freely. Multiplying lengths along $z\mapsto e^{\ii\theta}z$ by $t>0$ and keeping the horizontal metric fixed gives $S_t^d$. We write $X_t=S_t^d/\Gamma$, allowing $\Gamma$ to be trivial.
\begin{major}\label{bergerlaw}
For every compact interval $I\subset (0,\infty)$ and $t\in I\setminus\{1\}$, a single real basis, reordered for each $t$, satisfies
\[
 N^{-1}\sum_{j\le N}\|u_j\|_p\asymp_{I,n,\Gamma,p}
 N^{-(d-2)\delta_p/(2d)}\qquad (1\le p\le\infty).
\]
For $1\le p\le2$ this order is minimal up to constants, even with arbitrary unitary mixing within ties. In particular
\[
 b_p(X_t,N)\asymp_{I,n,\Gamma,p}N^{1-(d-2)\delta_p/(2d)} .
\]
At $t=1$ the power is $1-(d-1)\delta_p/(2d)$ for the sphere and for all three-dimensional lens spaces, with constants depending on the round quotient and $p$.
\end{major}
On the sphere and on these lens spaces the exponent at $p=1$ increases by $1/(4d)$ as soon as $t$ leaves the round value. For example, on a three-dimensional lens space it changes from $5/6$ to $11/12$.

\begin{remark}\label{rem:windows}
The jump depends on the use of exact eigenfunctions. The deformed eigenvalues in a round degree $k$ span at most $|t^{-2}-1|k^2$. A spectral window containing this cluster permits the round change of basis. Exact eigenvectors can mix only weights of equal eigenvalue, however small the splitting.
\end{remark}

\subsection{Projected relations}
The fourth moment along a Hopf fibre detects sums of four signed weights. Equal eigenvalues place the weights on a common quadratic level. We need to count the levels admitting contributions beyond the three pairings.

Fix $0<c_0<C_0$, $H>0$, $X\ge2$ and an integer $q_0\ne0$. For $M\in\mathbb Z\cap[c_0X^2,C_0X^2]$ write
\[
 R_M=\{(x,y)\in\mathbb Z^2:x^2-q_0y^2=M,\ |x|,|y|\le HX\},
 \qquad Y_M=\{y:(x,y)\in R_M\}.
\]
A zero sum of $\ell$ entries of $Y_M$, with repetitions allowed, \emph{lifts} if their first coordinates can be chosen in the box to give a zero vector sum. Let $\mathcal E_\ell$ consist of levels admitting a zero sum which does not lift.
\begin{major}\label{th:arithmetic}
For each fixed integer $\ell\ge3$ and every $\eps>0$,
\[
 \sum_{M\in\mathcal E_\ell}|R_M|
 \ll_{\ell,c_0,C_0,H,\eps} X^{2-2^{2-\ell}+\eps}
\]
uniformly over all nonzero integers $q_0$, including squares. At $\ell=4$ the exceptional levels are exactly those with an unpaired vanishing sum of four ordinates.
\end{major}
All points of an exceptional level are counted, including those outside the relation. Spectral semi-correlations on circles \cite{CKW,KS} also involve projection. Threefold additive energy on convex curves and lattice circles \cite{CDW,XZ} counts equal sums of three \emph{vectors}. At length four our exponent $7/4$ will give $O(J^{2-1/11+\eps})$ exceptional labels in the band $J\le k\le2J$.

\subsection{One basis for all Hopf weights in dimension three}
Identify $S^3$ with $\mathrm{SU}(2)$ by the first column and let $\rho_k=\operatorname{Sym}^k(\mathbb C^2)$. In the unit symmetric tensor basis $e_j$, the index $j$ counts the first coordinate factors. Our normalization is
\[
 U_{vw}(g)=\sqrt{k+1}\langle\rho_k(g)w,v\rangle,\qquad
 M_{k,a}=\frac{1+\max(a,k-a)}{\sqrt{1+\min(a,k-a)}} .
\]
\begin{mainprop}\label{prop:weight}
For integers $L\ge1$ and $k\ge0$ there is an orthonormal basis $(v_i)$ of $\operatorname{Sym}^k(\mathbb C^2)$ such that each $v_i$ is supported on one residue class of the tensor index $j\bmod L$ and
\[
 \|U_{v_i e_a}\|_p\asymp_{L,p}M_{k,a}^{1/2-1/p}
 \qquad(0\le a\le k,\ 1\le p\le\infty)
\]
simultaneously for all $i,a,p$. These orders are minimal up to constants among unit vectors of $\HH_{a,k-a}$ for $1\le p<2$ and maximal up to constants for $2<p\le6$. Here $\HH_{a,b}$ denotes the spherical harmonics of bidegree $(a,b)$ in $(z,\bar z)$.
\end{mainprop}

\subsection{How the proofs fit together}
Sections~\ref{basics} and~\ref{sec:localization} give local estimates on rectangles of labels. Summing their square roots in Section~\ref{sec:means} proves the mean estimate on spheres and on arbitrary unitary bidegrees, including congruence restrictions. This already settles Corollary~\ref{globalpower}. The individual assertion of Theorem~\ref{mainsharp} requires the additional estimates in Section~\ref{sec:individual}. A short gap improves localization in position, while a jump in scale improves localization in angle.

The argument for nonround metrics uses the first moment from Section~\ref{sec:means} for its upper bound. Theorem~\ref{th:arithmetic}, proved independently in Section~\ref{sec:quadratic}, controls resonances in the lower bound of Section~\ref{berger}. Both arguments bypass Section~\ref{sec:individual}. Section~\ref{lens} proves Proposition~\ref{prop:weight} and treats the round case for three-dimensional lens spaces.
\section{Spectral bounds, coherent frames and local cosines}\label{basics}
All volume and Haar measures are probabilities. Inner products are linear in the first entry. We write $A\lesssim B$ for $A\le CB$ with dependence on fixed dimensions, geometry, exponents and differentiation orders. In the deformation problem the constants are uniform on the parameter sets indicated in Theorem~\ref{bergerlaw}. For a Laplace eigenvalue $\lambda$ we first use $K=1+\sqrt\lambda$. In a spherical degree $k$ we use the comparable scale $K=1+k$.
\subsection{Spectral bounds}
\begin{lemma}\label{critical}
For $d\ge2$ and a Laplace eigenfunction $u$ of eigenvalue $\lambda$ with $\|u\|_2=1$ the following inequalities hold with $p_c=2(d+1)/(d-1)$ and $\delta_p=1/p-1/2$.
\begin{align}
 \|u\|_p&\gtrsim K^{-(d-1)\delta_p/2} &&(1\le p\le2),\label{critlow}\\
 \|u\|_p&\lesssim K^{(d-1)/2-d/p}\|u\|_1^{1-p_c/p} &&(p_c\le p\le\infty).\label{crithigh}
\end{align}
In particular $\|u\|_1\lesssim K^{-(d-1)/4}$ implies
$\|u\|_p\asymp K^{-(d-1)\delta_p/2}$ for every $1\le p\le\infty$.
\end{lemma}
\begin{proof}
We combine Sogge's estimate $\|u\|_{p_c}\lesssim K^{(d-1)/(2(d+1))}$ \cite{Sogge} with the endpoint estimate
$\|u\|_\infty\lesssim K^{(d-1)/2}\|u\|_1$ from the proof of Proposition~2 in \cite{SZ}. The latter also follows for complex functions by taking a real part after a phase change at a maximum. Interpolating $2$ between $p$ and $p_c$ gives \eqref{critlow}. Interpolating $p$ between $p_c$ and $\infty$ gives \eqref{crithigh}. For the final assertion interpolate with $2$ on either side, then use $1\le \|u\|_p\|u\|_{p'}$ for the reverse bounds.
\end{proof}
Thus a lower bound of maximal order at just one fixed $p>p_c$ implies $\|u\|_1\gtrsim 1$. This relates minimization at $p=1$ to the maximal growth question in \cite{Han}.

\begin{corollary}\label{univ}
For every smooth closed $d$-manifold, $d\ge2$, and $1\le p\le2$,
$b_p(X,N)\gtrsim N^{1-(d-1)\delta_p/(2d)}$.
\end{corollary}
\begin{proof}
Weyl's law puts the first $N$ frequencies below $C_X N^{1/d}$. Summing \eqref{critlow} over this prefix proves the bound.
\end{proof}
\subsection{Redistributing a quadratic cost}
The discrete Haar transform spreads the few expensive vectors over disjoint groups of inexpensive ones. The use of finite Haar matrices in orthogonal series goes back to Olevski\u{\i}, as discussed in \cite[p.~271]{Kaz}. Here the group sizes are chosen according to the given norm.
\begin{lemma}[Redistribution by the discrete Haar transform]\label{haar}
Let $F$ be any norm on a real or complex Hilbert space of dimension $D$, and let $(e_i)$ be an orthonormal basis. If $B^2=D^{-1}\sum_i F(e_i)^2$, a real orthogonal matrix acting on the list produces a basis $(u_i)$ with
$\max_i F(u_i)\le 2(2+\sqrt2)B$.
\end{lemma}
\begin{proof}
For each index with $F(e_i)>2B$ we form a group whose size is the smallest power of two at least $(F(e_i)/(2B))^2$. The sum of these sizes is at most $D/2$, so all groups can be filled from the remaining indices. In each group the large vector occupies the constant row of the orthogonal Haar matrix. Its cost per column is at most $2B$. The other rows are the normalized differences of the two halves of each dyadic interval. They are orthonormal by nesting or disjointness. A column sees at most one entry of size $2^{-j/2}$ at each scale $j\ge1$, contributing at most $2B(1+\sqrt2)$ in all. All ungrouped vectors already have norm at most $2B$.
\end{proof}

\subsection{The coherent integral}
The coherent states of a compact group give a convenient integral representation \cite{Perelomov}. In the two models below the initial state is a product tensor, which also controls fluctuations of its matrix coefficients.
Let $V$ be a $D$-dimensional irreducible unitary representation of a compact group $G$ acting by isometries of $X$, realized inside $L^2(X)$. The orbit $v_g=\pi(g)v_0$ of a unit vector defines the norm
\[
 \mathcal N(f)=D\int_G|\langle f,v_g\rangle|\,dg.
\]
\begin{lemma}[Frame comparison]\label{frame}
For $1\le p\le\infty$ one has
\[
 f=D\int_G\langle f,v_g\rangle v_g\,dg,\qquad
 \|f\|_p\le \|v_0\|_p\mathcal N(f),\qquad
 \|f\|_2\le\mathcal N(f)\le\sqrt D\|f\|_2 .
\]
\end{lemma}
\begin{proof}
The averaged rank-one projection commutes with the action and has trace one, so equals $I/D$. The triangle inequality gives the norm comparison, and Cauchy--Schwarz with the same identity bounds the orbit norm.
\end{proof}

\begin{lemma}[Centered words]\label{words}
Suppose $v_0$ is a product of $O(K)$ unit tensors in representations from a fixed finite list. Write $Z$ for a generator divided by $K$, and $z(g)=\langle Z v_g,v_g\rangle$. For a word $W_g$ of length $s$ in the centered letters $Z-z(g)$ and any fixed test $b\in V$,
\[
 \sup_g\|W_gv_g\|_2^2\lesssim_s K^{-s},\qquad
 \int_G|\langle W_gv_g,b\rangle|^2\,dg
       \lesssim_s D^{-1} K^{-s}\|b\|_2^2 .
\]
The bounds allow bounded finite linear combinations with bounded coefficients depending on $g$.
\end{lemma}
\begin{proof}
Each centered generator is $K^{-1}$ times a sum of single-slot actions centered on their respective factors. On expanding the squared norm, any slot occurring once has zero expectation. At most $s$ slots occur in a surviving term, so there are $O_s(K^s)$ assignments and the prefactor is $K^{-2s}$. For the integral conjugate all letters back to $v_0$ by $\pi(g)$. Compactness bounds the coefficients in a fixed Lie algebra basis. After Cauchy--Schwarz on the finite word list, Schur orthogonality integrates the squared coordinate of each rotated fixed vector into its squared norm times $\|b\|^2/D$.
\end{proof}
For a polynomial in normalized generators, substitution of their means will be called its scalar value. After subtracting this value only words of positive centered length remain. We specify the order of factors before making a substitution.
\subsection{Local cosine bases}\label{wsection}
We use the reflection method of lapped transforms and local cosines \cite{Malvar,CM,AWW}, in the finite-interval setting of \cite{Davis}. The sign at a block boundary will matter again for the involution in Section~\ref{lens}.

\smallskip\noindent\emph{Cosines and reflections.}
On $0\le u<B$ the two cosine systems indexed by $0\le\ell<B$ are
\begin{align*}
 C^{\mathrm{IV}}_\ell(u)
  &=\sqrt{2/B}\cos\!\left(\frac{\pi(\ell+1/2)}{B}(u+\tfrac12)\right),\\
 C^{\mathrm{II}}_\ell(u)
  &=\sqrt{(2-\delta_{\ell 0})/B}
       \cos\!\left(\frac{\pi\ell}{B}(u+\tfrac12)\right).
\end{align*}
Orthogonality follows by summing $\cos(\pi s(u+1/2)/B)$ over $u$, which gives zero for $1\le |s|<2B$. Under reflection in $-1/2$ and $B-1/2$ the extended functions have signs $(+,-)$ for type IV, $(-,+)$ for its reversal and $(+,+)$ for type II.

\smallskip\noindent\emph{Joining blocks.}
Let $w(s)=\sin(\pi(1+\psi(s))/4)$, where $\psi$ is smooth, increasing on $(-1,1)$, odd and equal to $1$ on $[1,\infty)$. Then $w(s)^2+w(-s)^2=1$. At an interface $a$ the adjacent reflection signs must be opposite. If the right block has left sign $\varepsilon$, the coordinates $(a-1-d,a+d)$, $0\le d<M$, are rotated by
\begin{equation}\label{eq:cosine-rotation}
 \begin{pmatrix} c_d&\varepsilon s_d\\
               -\varepsilon s_d&c_d\end{pmatrix},
 \qquad
 c_d=w((d+\tfrac12)/M),\quad s_d=w(-(d+\tfrac12)/M).
\end{equation}
With half-widths $M_-,M_+$ at the two ends of a block and $M_-+M_+\le B$, the pairs are disjoint. The reflected part of each cosine has precisely the sign of its extension. Thus the rotated function is its extended cosine times
\begin{equation}\label{eq:cosine-window}
 W(u)=w((u+\tfrac12)/M_-)\,
       w((B-u-\tfrac12)/M_+).
\end{equation}
A zero width means a sharp cutoff on that side. When $M_\pm\asymp B$, integrating derivatives of this formula gives $|\Delta^s W|\lesssim_s B^{-s}$ for every fixed forward difference order, including across the support boundary.
\begin{lemma}\label{windows}
Let $1\le U\le w$. On an integer interval of length $w$ there is a real orthonormal basis indexed by blocks $I$ and frequencies $j=0,\ldots,b_I-1$. With $a$ the start and $b=b_I$ the length, its functions have the form
\[
  \sqrt{2/b}\,W_I(x-a)
  \cos\!\left(\pi(j+\tfrac12)(x-a+\tfrac12)/b\right).
\]
The support stays inside the interval and occupies $O(b)$ successive sites. For every fixed $s\ge0$, the zero extension satisfies $|\Delta^s W_I|\lesssim_s b^{-s}$ under forward differences. Also
\[
 b\lesssim U,\qquad \sum_I b_I=w,\qquad
 \#\{I\}\lesssim w/U+\log(2U),\qquad \sum_I b_I^{-1}\lesssim 1+w/U^2 .
\]
When $U=w$ one has $\sum_I\sqrt{b_I}\lesssim\sqrt w$.
\end{lemma}
\begin{proof}
The block size is determined by the largest integer $j\ge0$ with $2^j\le U$ and $3\cdot 2^j-2\le w$. At each end the lengths double from $1$ to $2^{j-1}$ when $j\ge1$. The middle consists of blocks of length $2^j$, with any remainder added to the last one. Since $2^j\asymp U$, the assertions on lengths follow from geometric sums. Neighboring lengths are comparable.
Type IV on all blocks has the required opposite signs at each interface. With $M=\lfloor\min(B,B')/3\rfloor$ at a join of lengths $B,B'$ the rotations are disjoint. Only blocks of bounded length can have a missing transition, and there the zero extension satisfies the same difference bounds directly.
\end{proof}
\section{Branching coordinates and a common packet estimate}\label{sec:localization}
Our two representations have a basis indexed by integer arrays. A localized cosine change of basis on these arrays produces a simultaneous bound in the labels and their conjugate angles. We first explain the two scales on the two-sphere.

\subsection{A single angular variable}
At degree $k$ on $S^2$ the label $m$ runs from $-k$ to $k$. After a choice of phases the raising operator has coefficient $\sqrt{(k-m)(k+m+1)}$. In the interior this coefficient is large and varies little on an interval of length $\sqrt{k}$. Such an interval has room for the same number of orthogonal cosines. The limiting scale near the top is instead $\sqrt{k-m+1}$, the square root of the distance to the endpoint in lattice units.

For example, the grid estimate proved below gives, on the nonnegative half with $K=k+1$, a total squared cost bounded by a constant times
\[
 \sum_{m=0}^k\left(\sqrt{\frac K{k-m+1}}+\sqrt{\frac K{m+1}}\right)
 \lesssim K.
\]
The second term accounts for cutting the chain at zero in order to form real functions. In higher dimensions several adjacent gaps can be small at once. The difficulty is to retain a summable estimate at their intersections.

\subsection{The orthogonal chain}\label{roundmat}
Let $\HH_k(\mathbb R^{d+1})$ be the degree $k$ harmonic polynomials restricted to $S^d$, $d\ge2$. We use pullback by the inverse point action, $\pi(g)f(x)=f(g^{-1}x)$. With
\[
 X_{ab}=x_a\partial_b-x_b\partial_a,\quad H_{ab}=-\ii X_{ab},
 \quad J_j=X_{j,j+1},\qquad \mathsf C_j=\sum_{a<b\le j}H_{ab}^2 ,
\]
$X_{ab}$ represents the skew matrix $E_{ab}-E_{ba}$. The standard separation of variables and irreducibility are described in \cite[Ch.~1]{DX}. We specify the normalization in order to fix the signs of the shifts.

Starting with the circle harmonics $(x_1\pm\ii x_2)^{|m|}$ of signed weight $m$, extend a unit $Y_l$ in $j$ variables to degree $l_+\ge l$ in $j+1$ variables, $j\ge2$, by
\begin{equation}\label{eq:sphere-extension}
 (\kappa_j h_N^\lambda)^{-1/2}\rho^N G_N^\lambda(t/\rho)Y_l(x),\qquad
 N=l_+-l,\quad \lambda=l+(j-1)/2,\quad \rho^2=|x|^2+t^2 .
\end{equation}
Here $t=x_{j+1}$, $\kappa_j=\Gamma((j+1)/2)/(\sqrt\pi\,\Gamma(j/2))$,
$G_N^\lambda=C_N^{(\lambda)}$ is the Gegenbauer polynomial and
$h_N^\lambda=\pi 2^{1-2\lambda}\Gamma(N+2\lambda)/(N!(N+\lambda)\Gamma(\lambda)^2)$ is its squared norm for $(1-t^2)^{\lambda-1/2}dt$ \cite[Tables 18.3.1, 18.9.1 and (18.9.19)]{DLMF}. The factor $\kappa_j$ comes from the probability measure. The resulting basis $\xi_x=e_{\ell}$ is indexed by
\[
 x=(m,l_3,\ldots,l_d),\qquad |m|=|l_2|\le l_3\le\cdots\le l_{d+1}=k,\qquad l_2=m .
\]
The real extension factors preserve conjugation under $m\mapsto-m$. Since extension intertwines the old rotations,
\begin{equation}\label{eq:sphere-casimir}
 H_{12}e_\ell=m e_\ell,\qquad \mathsf C_j e_\ell=l_j(l_j+j-2)e_\ell\quad(2\le j\le d+1).
\end{equation}
For $3\le j\le d$ let $l=l_j$, $l_+=l_{j+1}$, $v=|l_{j-1}|$, and let $\delta_j$ increment $l_j$. The rotation has entries
\begin{align}
 J_j e_{\ell}
 &= a_j(l_+,l,v)e_{\ell+\delta_j}
       -a_j(l_+,l-1,v)e_{\ell-\delta_j},\label{eq:sphere-ladder}\\
 a_j(l_+,l,v)^2
 &=\frac{(l_+-l)(l_++l+j-1)(l-v+1)(l+v+j-2)}
              {(2l+j-2)(2l+j)} .\label{eq:sphere-coefficient}
\end{align}
Throughout both branching constructions, square roots of edge weights are positive and terms leaving the pattern set are omitted before evaluation. Here is a derivation of the forward sign and magnitude. Since $J_j\rho=0$, differentiating \eqref{eq:sphere-extension} at $\rho=1$ gives, up to normalization,
\[
 2\lambda G_{N-1}^{\lambda+1}(t)x_jY_l(x)-tG_N^\lambda(t)\partial_jY_l(x).
\]
The decomposition $x_jY_l=P_{l+1}+|x|^2\partial_jY_l/(2l+j-2)$ with $P_{l+1}$ harmonic leaves only the degrees $l\pm1$. The lower labels are fixed by commutation. The Gegenbauer recurrence \cite[Ch.~IV]{Szego} at the previous step shows that the coefficient of $Y_{l+1}$ in $P_{l+1}$ is positive, with square $(l-v+1)(l+v+j-2)/((2l+j-2)(2l+j))$. For $N>0$ the squared normalization ratio supplies $4\lambda^2 h_{N-1}^{\lambda+1}/h_N^\lambda=N(N+2\lambda)$. This gives \eqref{eq:sphere-coefficient}, and skew-adjointness fixes the backward sign.

At the bottom $W=X_{13}+\ii X_{23}$ satisfies $[H_{12},W]=W$. In the initial phases
\begin{equation}\label{eq:sphere-bottom}
 W e_\ell=\epsilon_m\sqrt{(l_3-m)(l_3+m+1)}\,e_{\ell+\delta_2},
 \qquad \epsilon_m=\begin{cases}1&m\ge0,\\-1&m<0.\end{cases}
\end{equation}
For $m\ge0$, $(\partial_1+\ii\partial_2)(x_1+\ii x_2)^m=0$ and multiplication by $x_1+\ii x_2$ gives the next circle harmonic. The same normalization ratio applies. For $m<0$ the sign follows from $W^*=-\overline W$. Rephasing the negative slice by $(-1)^m$ makes all raising coefficients positive, including at the crossing, without affecting higher shifts. The zero slice is real. Even degrees descend to $\RP^d$.

\smallskip\noindent\emph{Coherent states.}
Write $K=k+1$, $\nu=d-1$ and $D=\binom{k+d}d-\binom{k+d-2}d\asymp K^\nu$. The map from trace-free symmetric tensors to harmonic polynomials by bilinear contraction is unitary up to a scalar by irreducibility. An orthonormal real pair $u,v$ gives the unit tensor $z^{\otimes k}$ for $z=(u+\ii v)/\sqrt2$ because $z\cdot z=0$. Its image $\psi_z$ is the normalized rotation of $(x_1+\ii x_2)^k$. Under probability volume, $T_0=x_1^2+x_2^2$ has beta law with parameters $1,\nu/2$, so
\begin{equation}\label{eq:sphere-coherent}
 \|\psi_z\|_1=\mathbb E(T_0^{k/2})/\sqrt{\mathbb E(T_0^k)}\asymp_d K^{-\nu/4}.
\end{equation}
On one tensor factor the expectation of $-\ii(E_{ab}-E_{ba})$ is $\mu_{ab}=u_a v_b-u_b v_a$. Hence $\langle H_{ab}\psi_z,\psi_z\rangle=k\mu_{ab}$ and the classical labels are
\begin{equation}\label{eq:sphere-actions}
 s_2=k\mu_{12},\qquad
 s_j=k\left(\sum_{1\le a<b\le j}\mu_{ab}^2\right)^{1/2}
 \quad(3\le j\le d+1).
\end{equation}
These are the signed first coordinate and the lengths of successive projections of $k u\wedge v$, with $|s_2|\le s_3\le\cdots\le s_{d+1}=k$.
\subsection{The unitary chain}\label{unitary}
On $S^{2n-1}$, $n\ge2$, let $V=\HH_{a,b}$, $k=a+b$, $K=k+1$ and $\nu=2n-3$. We describe the same pullback convention in row coordinates. The left point action $g\cdot z=zg^{-1}$ gives
\[
  (\pi(g)F)(z)=F(zg),\qquad
  E_{pq}=z_p\,\partial_{z_q}-\bar z_q\,\partial_{\bar z_p}.
\]
Here $E_{pq}$ denotes the complexified infinitesimal action of the
matrix unit, so $E_{pq}^*=E_{qp}$. This unitary module is irreducible
of highest weight $(a,0,\ldots,0,-b)$ and has dimension
\begin{equation}\label{eq:unitary-dimension}
 D=\frac{k+n-1}{n-1}
       \binom{a+n-2}{n-2}\binom{b+n-2}{n-2}.
\end{equation}
See \cite[Section 7.1]{Humphries}.
A unit highest vector is the normalization $v_0$ of $F_0=z_1^a\bar z_n^b$, and $v_g=\pi(g)v_0$. Under the unitary identification with the highest weight summand of $(\mathbb C^n)^{\otimes a}\otimes((\mathbb C^n)^*)^{\otimes b}$, it corresponds to $e_1^{\otimes a}\otimes(e_n^*)^{\otimes b}$. This weight space is one-dimensional in the tensor product and the generators act by sums over slots. The squared coordinate moduli have the uniform law on the simplex. Thus for $t>0$
\[
 I_t=\int_{S^{2n-1}} |F_0|^t
 =\frac{\Gamma(n)\Gamma(1+ta/2)\Gamma(1+tb/2)}
        {\Gamma(n+tk/2)}.
\]
In particular, $I_2=(n-1)!\,a!\,b!/(n+k-1)!$. Stirling's estimates,
with bounded arguments treated separately, give
\begin{equation}\label{eq:unitary-Lone}
 \|v_g\|_1=\frac{I_1}{\sqrt{I_2}}
 \asymp \frac{((a+1)(b+1))^{1/4}}{K^{(2n-1)/4}}
 \asymp \frac{(1+\min(a,b))^{1/4}}{K^{(n-1)/2}}
 \lesssim K^{-\nu/4}.
\end{equation}
The estimate is uniform up to $ab=0$ since $\Gamma(1+s/2)/\sqrt{\Gamma(1+s)}\asymp 2^{-s/2}(1+s)^{1/4}$ for $s\ge0$.

\smallskip\noindent\emph{Branching and phases.}
Along the chain of upper left subgroups the Gelfand--Tsetlin patterns
$x\in\mathcal X$ have rows
$\lambda_j=(A_j,0,\ldots,0,-B_j)$ for $2\le j\le n$, with
$(A_n,B_n)=(a,b)$, and a signed bottom row $\lambda_1=(m)$.
The $\nu$ integer coordinates satisfy
\[
 0\le A_2\le\cdots\le A_n,\qquad
 0\le B_2\le\cdots\le B_n,\qquad -B_2\le m\le A_2.
\]
For $n=2$ only $m$ varies. Let $\xi_x$ be the orthonormal pattern
basis, with phases as below, and write $f_g(x)=\langle v_g,\xi_x\rangle$.
The vector $e_i$ increments the corresponding pattern coordinate.
In particular
\begin{equation}\label{eq:unitary-m}
 E_{12}\xi_x=\sqrt{(A_2-m)(B_2+m+1)}\,\xi_{x+e_m}.
\end{equation}
For $2\le j<n$, abbreviate
$A=A_j,\ B=B_j,\ X=A+B,\ A_+=A_{j+1},\ B_+=B_{j+1}$.
Then
\begin{equation}\label{eq:unitary-shift}
 E_{j,j+1}\xi_x=c_A(x)\xi_{x+e_A}+c_B(x)\xi_{x-e_B},
 \qquad c_A,c_B\ge 0.
\end{equation}
For $j\ge3$ set $(A_-,B_-)=(A_{j-1},B_{j-1})$. The nonzero
coefficients are given by
\begin{align}
 c_A^2 &=
 \frac{(A_+-A)(A-A_-+1)(A+B_++j)(A+B_-+j-1)}
 {(X+j-1)(X+j)},\label{eq:unitary-A}\\
 c_B^2 &=
 \frac{(B_+-B+1)(B-B_-)(B+A_++j-1)(B+A_-+j-2)}
 {(X+j-2)(X+j-1)}.\label{eq:unitary-B}
\end{align}
At $j=2$ use $(A_-,B_-)=(m,0)$ in \eqref{eq:unitary-A} and
$(A_-,B_-)=(0,-m)$ in \eqref{eq:unitary-B}. In particular the numerator
of \eqref{eq:unitary-B} contains $B(B+m)$. All reverse entries are evaluated at the forward source. In the Gelfand--Tsetlin formulas \cite[Theorems 2.1, 2.3 and Proposition 2.4]{Molev}, interlacing gives a positive admissible raising entry. Multiplying it by the reverse entry at the new pattern gives the normalized square by adjointness. Cancelling the intermediate zero rows in this product yields \eqref{eq:unitary-A}--\eqref{eq:unitary-B}, with a single lower factor at $j=2$.

\smallskip\noindent\emph{Classical labels.}
The central operators of the $j$-th subalgebra that we need are
\[
 T_j=\sum_{p\le j} E_{pp},\qquad
 C_j=\sum_{p,q\le j} E_{pq}E_{qp}.
\]
Centrality follows from the matrix-unit commutators. On the pattern
line of $x$ the eigenvalues for $j\ge2$ are
\begin{equation}\label{eq:unitary-central}
 t_j=A_j-B_j,\qquad
 c_j=A_j^2+B_j^2+(j-1)(A_j+B_j).
\end{equation}
On a highest vector of row weight $\lambda_j$ the off-diagonal
terms of $C_j$ sum to
$\sum_{p<q\le j}(\lambda_{jp}-\lambda_{jq})$.
Also $T_1=E_{11}$ has eigenvalue $m$.
In particular, $2C_j-T_j^2$ has eigenvalue $(A_j+B_j)(A_j+B_j+2j-2)$, so the joint spectrum recovers the array. For $M(g)=g\operatorname{diag}(a,0,\ldots,0,-b)g^*$ the tensor expectation of the matrix unit is the trace pairing with $M(g)$,
\begin{equation}\label{eq:unitary-mu}
 \mu_{pq}(g)=K^{-1}\langle E_{pq}v_g,v_g\rangle=K^{-1}M(g)_{qp}.
\end{equation}
The leading $j$-corner $\mu_{[j]}$ is a difference of two positive matrices of rank at most one. For $j\ge2$ write $\tau_j=\operatorname{tr}\mu_{[j]}$ and $\varsigma_j=(2\operatorname{tr}(\mu_{[j]}^2)-\tau_j^2)^{1/2}$. Its extreme eigenvalues, multiplied by $K$, are $\alpha_j$ and $-\beta_j$, where
\begin{equation}\label{eq:unitary-actions}
  m(g)=K\mu_{11}(g),\qquad
  \alpha_j(g)=\tfrac K2(\varsigma_j+\tau_j),\qquad
  \beta_j(g)=\tfrac K2(\varsigma_j-\tau_j).
\end{equation}
Interlacing puts the labels in the continuous pattern polytope. The scalar substitution in $2C_j-T_j^2$ is $(\alpha_j+\beta_j)^2$, and each entry of the corresponding corner of $M$ is bounded by $\alpha_j+\beta_j$.

The Hopf circle acts on $\HH_{a,b}$ by the weight $a-b$. Harmonic decomposition splits the round degree $k$ space into these orthogonal bidegrees. Pullback from $\CP^{n-1}$ selects $a=b$ since the Hopf submersion has constant fibre volume and preserves the horizontal Dirichlet form and probability norms.
\subsection{Localization of the classical labels}
The two chains now use the same scales. We use $K=k+1$, $R=\sqrt K$ and denote the number of array coordinates by $\nu$. Thus $\nu=d-1$ on the sphere and $\nu=2n-3$ in the unitary model. Here $k$ is the spherical degree, $a+b$ in the second model. We take $k\ge1$ throughout the packet estimates. A coordinate may be fixed in a degenerate bidegree. In either model write $v_g$ for the coherent vector, $\xi_x$ for the chosen orthonormal basis and $f_g(x)=\langle v_g,\xi_x\rangle$ for its array, extended by zero.

The integer labels have continuous counterparts $\ell(g)$ in lattice units from \eqref{eq:sphere-actions} and \eqref{eq:unitary-actions}. These are $(s_2,\ldots,s_d)$ in the orthogonal case and
$(M_{11},\alpha_2,\beta_2,\ldots,\alpha_{n-1},\beta_{n-1})$ in the unitary case. In the latter write $s_j=A_j+B_j$, $s_j^*=\alpha_j+\beta_j$, $t_j^*=\alpha_j-\beta_j$. The operator $Z_j=2C_j-T_j^2$ has eigenvalue $s_j(s_j+2j-2)$ and scalar substitution $(s_j^*)^2$. Working with the quadratic operator gives a position estimate even where the square root is singular.
\begin{lemma}[Localized tests]\label{lem:position}
Suppose a fixed vector $b'$ is supported within distance $CR$ of a fixed integer label $x^0$. Let $W_g$ be any word of length $h$ in centered generators divided by $K$. With $\omega=|\ell(g)-x^0|/R$ and any fixed $p\ge0$,
\begin{equation}\label{eq:test}
 \int (1+\omega)^p|\langle W_g v_g,b'\rangle|^2\,dg
 \lesssim_{p,h,C} D^{-1}R^{-2h}\|b'\|_2^2 .
\end{equation}
For $\Lambda\ge1$ the event $\omega\le \Lambda$ has measure $O((\Lambda R)^\nu/D)$. In the spherical and balanced unitary cases $\ell$ has the uniform probability distribution on the continuous label polytope.
\end{lemma}
\begin{proof}
For the unweighted estimate apply Lemma~\ref{words}. It suffices to bound arbitrary even moments coordinate by coordinate. For either a quadratic action operator or a spherical partial Casimir $Z$, denote the scalar substitution by $s^2$ and the label eigenvalue by $\hat t(\hat t+c)$. Here $s,\hat t\ge0$ and $c$ is fixed. With $t=\hat t(x^0)$ we compare
\[
 B_g=\frac{Z-s^2}{R(s+t+R)},\qquad
 E=\frac{Z-t^2}{R(t+R)} .
\]
The scalar difference $B_g-\frac{t+R}{s+t+R}E$ has modulus $u(s+t)/(s+t+R)$ with $u=|s-t|/R$. This is at least $u/2$ for $u\ge1$. Both operators are affine functions of $Z$ and commute. As the eigenvalues of $E$ are bounded on the test support, expanding a power $m'$ of the difference reduces the estimate to pairings of $B_g^qW_gv_g$ with $E^{m'-q}b'$. This order keeps $E$ on the test side. Each generator entering $Z$ has unscaled mean at most $s$ in modulus. The coefficients of the extra centered letters of degree one and two in $B_g$ are thus $O(R)$ and $O(R^2)$, absorbed by Lemma~\ref{words}. Linear subtraction divided by $R$ treats the signed bottom and the trace, hence also the difference of the two unitary actions.
Integrating $\sum_x|f_g(x)|^2=1$ over $\omega\le \Lambda$ gives the volume bound. For $|x-x^0|\le 2\Lambda R$ use Schur's $1/D$ for each of $O((\Lambda R)^\nu)$ labels. For the other labels apply \eqref{eq:test} with empty word, test $\xi_x$, center $x$ and $p>\nu$, then sum over dyadic distances from $x^0$.

Finally take spherical degrees $k\to\infty$ or balanced pairs $(a,b)=(\kappa,\kappa)$ with $\kappa\to\infty$. Write $b_*=k$ or $b_*=\kappa$, respectively. The joint probability $|f_g(x)|^2\,dg$ with counting measure in $x$ has uniform discrete label marginal and Haar group marginal. Using \eqref{eq:test} with $p=2$ and test $\xi_x$ and summing gives mean squared distance $O(b_*^{-1})$ between $\ell/b_*$ and $x/b_*$. The latter tends in law by Riemann sums to normalized Lebesgue measure on the degree-one polytope. The law of $\ell/b_*$ is independent of $b_*$, proving the last claim. The rescaled density in lattice units is $O(D^{-1})$.
\end{proof}
\subsection{Whitney rectangles and progressions}\label{sec:rectangles}
The shortest gap touching a label determines the usable width of its window. We partition the arrays first, so that this width is comparable across each rectangle.
Separate $m>0$, $m=0$ and $m<0$. On $m\ge0$ the spherical chain consists of $m,l_3,\ldots,l_d$ with endpoint $k$. The unitary chains consist of $m,A_2,\ldots,A_{n-1}$ and $B_2,\ldots,B_{n-1}$ with endpoints $a,b$. At $m=0$ omit the fixed coordinate from the chains. Reflection of $m$, with interchange of the two unitary chains and their endpoints when applicable, describes the other slice.

In any increasing chain $0=y_0\le y_1\le\cdots\le y_p\le y_{p+1}$ with fixed endpoints put
\[
 d_i=y_i-y_{i-1}+1,\qquad D_i=\min(d_i,d_{i+1})\quad(1\le i\le p),
\]
using also $d_{p+1}=y_{p+1}-y_p+1$. On the zero slice $D_m=1$. We use rectangles $Q$ with side cardinalities $w_i\gtrsim D_i$ on which the gaps $d_i$ and heights $1+y_i$ are comparable to their values anywhere on $Q$.
To construct them, use identical rules independently on each chain. Start with a box of dyadic side in $[K,2K)$, starting each coordinate at zero except for a strictly positive first entry, which starts at one. Discard boxes disjoint from the chain. For a gap with largest incident side $h>1$ and minimum below $4h$, bisect a largest incident side, breaking ties deterministically. At termination all gaps are positive and comparable, since the oscillation is at most $2(h-1)$ and a constant gap on a retained box is positive. Heights are sums of gaps up to factors depending only on the chain length. At the last bisection of any side the offending gap was at most $6h$ throughout the parent, giving the side lower bound. An unsplit side satisfies this bound directly.

We use a fixed progression step $L_0$ to preserve the characters of finite diagonal groups in Section~\ref{sec:means}. All coordinates are split into residue classes modulo $L_0$. On spheres and for the individual projective estimate $L_0=1$. In each nonempty progression use Lemma~\ref{windows} in its own integer variable with upper length comparable to $\sqrt{\min_Q D_i}$, truncated to the progression length. Denote the lengths of its pieces by $b_i$ and count them with multiplicity over all residues. Since $w_i\gtrsim D_i$ and $L_0$ is fixed, the resulting estimates are
\begin{equation}\label{eq:windows}
 b_i\lesssim\sqrt{D_i},\quad
 \sum_{b_i} b_i=w_i,\quad N_i:=\#\{b_i\}\lesssim w_i/\sqrt{D_i},\quad
 \sum_{b_i} b_i^{-1}\lesssim 1+w_i/D_i.
\end{equation}
In particular the logarithmic number of dyadic end pieces is absorbed by $w_i/\sqrt{D_i}$. For a product of pieces fix a representative $x^0$ in the underlying product. Its windows are within $O(\sqrt{D_i})$ of $x_i^0$, hence within $O(R)$ of $x^0$.
\subsection{Localization in a conjugate angle}
In the interior of the label interval on $S^2$, the raising operator $W/K$ behaves like a weighted translation, with scalar value given by its expectation on the coherent orbit. The argument of this value determines the angular location of the Fourier coefficients modulo $\pi$. The difference below measures departure from those two angles. In higher rows a second, smaller shift will be allowed.
Write $T_\tau f(x)=f(x+\tau)$ and $T_\pm=T_{\pm e_i}$. In each direction we will use a polynomial $P$ of degree at most two in the generators divided by $K$, held fixed on the product and its translates. Let $p(g)$ be its scalar substitution, $z=p(g)/|p(g)|$ with $z=1$ at zero, $Y=P-z^2P^*$ and $D_z=T_- -z^2T_+$. On the labels the primary and possible secondary steps of $P$ are
\[
 P\xi_x=w(x)\xi_{x+e_i}+v(x)\xi_{x+t},
\]
with $t=-e_i$ or $t=-e_j$ for a distinct direction $j$. All entries here are real, and missing terms are zero.

\begin{lemma}\label{lem:phase}
Let $H>0$. If $H$ exceeds a sufficiently large fixed constant, assume the following bounds on the product and on the bounded neighborhoods required by the difference order.
\begin{enumerate}
\item In the expansion of $P$ in centered normalized letters, quadratic coefficients are bounded and linear coefficients are $O(\beta(1+\omega))$, with $\beta\gtrsim R^{-1}$.
\item With $\sigma=\beta H/R$, the primary steps are valid, secondary admissibility is constant along primary translates, and for all required primary differences
\[
 w\asymp\sigma,\qquad |\Delta_i^j w|\lesssim_j\sigma H^{-2j},\qquad
 |\Delta_i^j v|\lesssim_j (\beta/R)H^{-j}.
\]
\end{enumerate}
For a fixed test vector $b'$ supported on the product windows or bounded primary translates,
\begin{equation}\label{eq:phase}
 \int|\langle D_z^h f_g,b'\rangle|^2\,dg
 \lesssim_h D^{-1}H^{-2h}\|b'\|_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
For bounded $H$ expand the translates directly and use Schur. Otherwise scalar cancellation removes the constant term of $Y$. For a fixed local test supported within $O(R)$ of the representative, a term of $Y^p$ with $a'$ linear and $p-a'$ quadratic factors costs at most
\[
 C_p D^{-1/2}\|b'\|_2\,\beta^{a'} R^{-2p+a'}
 \lesssim_p D^{-1/2}\|b'\|_2(\beta/R)^p
\]
in $L^2(dg)$ by \eqref{eq:test}. With $w_-=T_-w$ the row identity is
\[
 D_z F=w_-^{-1}YF+z^2(w/w_--1)T_+F
 -\frac{v(\cdot-t)}{w_-}T_{-t}F+z^2\frac{v}{w_-}T_tF .
\]
Terms with absent edges are omitted. For $j$ differences of the first coefficient the bound is $O(\sigma^{-1}H^{-j})$ and for the others $O(H^{-1-j})$ after factoring out the phases. The product rule takes the form
\[
 D_z(cF)=(T_-c)D_z F+z^2(T_-c-T_+c)T_+F .
\]
Induction, commuting a difference through a translation and applying the row identity at that translate, gives terms
\[
 z^{2l} c(x) T_\tau Y^p f_g,\qquad
 |\Delta_i^j c|\lesssim \sigma^{-p}H^{-h+p-j},\qquad p\le h.
\]
When the row identity is used at a translated site, its input is $Y^p f_g$ at that site. The admissibility of each secondary edge is constant along the primary interval, so a missing edge vanishes throughout the differences. The product rule either differentiates a coefficient, adds a residual term, or appends $Y$ at cost $\sigma^{-1}$. This proves the induction with $Y$ always acting before translation. After removing the scalar phase the translated test is fixed, has norm at most $\|c\|_\infty\|b'\|_2$ and remains within $O(R)$ of the center. The centered-word estimate now gives \eqref{eq:phase} since $\beta/(R\sigma)=H^{-1}$.
\end{proof}
\subsection{The squared cost of a rectangle}
In progression coordinates $x=\gamma+L_0 y$, write $B=\prod b_i$, and let $W_i$ be the windows. On the full frequency grid we have
\[
 \theta_i=\frac{\pi(h_i+1/2)}{b_i},\quad 0\le h_i<2b_i,\qquad
 F_g(\theta)=B^{-1/2}\sum_y f_g(\gamma+L_0 y)\prod_i W_i(y_i)e^{-\ii y\cdot\theta}.
\]
When $L_0=1$ we always take $\gamma=0$. Thus $F_g(\theta)=\langle v_g,b_\theta\rangle$ for a fixed test of bounded norm. Writing $\zeta_i$ for the phase $z$ in direction $i$ in Lemma~\ref{lem:phase} and fixing an integer $M_0>10\nu+10$, we put
\[
 q_i=|e^{-\ii \theta_i}-\zeta_i^{2L_0} e^{\ii \theta_i}|,\quad
 a'_i=b_i^{-1}+H_i^{-1},\qquad
 \cW_0=1+\omega^{2M_0}+\sum_i(q_i/a'_i)^{2M_0}.
\]
Under the hypotheses of that lemma, at every frequency
\begin{equation}\label{eq:grid}
 \int\cW_0 |F_g(\theta)|^2\,dg\lesssim D^{-1}.
\end{equation}
On the progression the multiplier $e^{-\ii\theta_i}-\zeta_i^{2L_0} e^{\ii\theta_i}$ corresponds to the difference by one step in either direction. On the full array this difference factors as
\[
 T_-^{L_0}-\zeta_i^{2L_0}T_+^{L_0}
 =D_{\zeta_i}\sum_{h=0}^{L_0-1}\zeta_i^{2h}T_-^{L_0-1-h}T_+^h.
\]
In the $M_0$-fold product rule, a difference hitting the window is an ordinary two-site difference on the progression. Lemma~\ref{windows} controls this difference through the endpoints by zero extension. With $j$ differences on the array, the factorization leaves bounded translates of the tests in \eqref{eq:phase}, of norm $O(b_i^{-M_0+j})$, times unimodular phases. Their total $L^2(dg)$ cost is $O(D^{-1/2}(a'_i)^{M_0})$. The position term follows from \eqref{eq:test}.
We write $\mathcal C$ for the sum of $\cN(u)^2$ of the cosine packets in this product and $\mathcal C(Q)$ for its sum over products. For any positive weight $\cW$ satisfying \eqref{eq:grid} in place of $\cW_0$, the cosine expansion and Cauchy--Schwarz give
\begin{equation}\label{eq:transfer}
 \mathcal C\lesssim D^2\sum_\theta\left(\int|F_g(\theta)|\,dg\right)^2
 \lesssim D\int\sum_\theta\cW^{-1}\,dg .
\end{equation}
Each sign choice occurs with bounded multiplicity. Translating grid axes by $\pi$ permutes the grid. For $\cW=\cW_0$ use shells $\Lambda/2<\cW^{1/(2M_0)}\le \Lambda$ for dyadic $\Lambda\ge1$. The position constraint has measure at most $C(\Lambda R)^\nu/D$ by Lemma~\ref{lem:position}. At fixed $g$ there are at most $C\Lambda m_i$ admissible angles in direction $i$, where
\[
 m_i=\min\{b_i,1+b_i/H_i\}.
\]
This follows from the spacing and the two simple zeros of the translated sine. Thus $\mathcal C\lesssim R^\nu\prod_i m_i$ by dyadic summation. Whenever the scales are comparable across $Q$, summing over lengths gives
\begin{equation}\label{eq:rectangle}
 \mathcal C(Q)\lesssim |Q|\prod_i
 \min\{R,R/\sqrt{D_i}+R/H_i\},
\end{equation}
since $\sum_{b_i}m_i\le\min(w_i,N_i+w_i/H_i)$.
\subsection{Orthogonal shifts}\label{sec:round}
For $L_0=1$ the nonnegative part of the spherical chain has coordinates
\[
 x_0=0,\qquad x_1=m,\qquad x_i=l_{i+1}\quad(2\le i\le \nu),\qquad x_{\nu+1}=k .
\]
The bottom entry remains signed on translated arrays and on the classical orbit. We use $z_i=x_i+1$, $a_i=x_i-x_{i-1}+1$ and $D_i=\min(a_i,a_{i+1})$ in the size formulas. The following scales in Lemma~\ref{lem:phase} are evaluated at the product representative, using the rotations of Section~\ref{roundmat}.
\[
 \beta_1=1,\quad H_1^2=z_2a_2/K,\qquad
 \beta_i=z_{i+1}/K,\quad H_i^2=\frac{a_{i+1} z_i a_i}{Kz_{i+1}}\quad(i\ge2).
\]
Here $z_2=K$ for $\nu=1$. For $m$ take $P=(X_{13}+\ii X_{23})/K$ in the rephased basis of Section~\ref{roundmat}, so the nonzero column entry is $\sqrt{(l_3-m)(l_3+m+1)}/K$, including edges across zero. If $H_1$ is large both affine factors are $\gtrsim H_1^2$ on the required translates. Their product is comparable to $K H_1^2$. The difference bounds follow by differentiating the positive square roots.
In a higher row $J_j$ couples two opposite steps. The commutator with $\mathsf C_j$ multiplies each entry by the signed change in the Casimir eigenvalue. Adding a multiple of $J_j$ cancels the backward step at the center, leaving an error proportional to the distance from that center.
For $i\ge2$ write $j=i+1$, $l=x_i$, $l_+=x_{i+1}$, $v=x_{i-1}$, $l_0=x_i^0$, and $J_j=X_{j,j+1}$. Set
\[
 P=\frac{[\mathsf C_j,J_j]+(2l_0+j-3)J_j}{2K^2},\qquad
 [\mathsf C_j,J_j]=\sum_{b<j}(H_{bj}H_{b,j+1}+H_{b,j+1}H_{bj}).
\]
The commutator follows from $[H_{bj},J_j]=H_{b,j+1}$. In the reduced formula all unscaled means have magnitude at most the next classical action. Hence the centered linear coefficients are $O(\beta_i(1+\omega))$ whenever $z_{i+1}\ge R$. The eigenvalue differences and the raising coefficient $a_j(l_+,l,v)$ of Section~\ref{roundmat} give the primary and secondary weights for steps $e_i,-e_i$,
\[
 w(x)=\frac{(l+l_0+j-2)a_j(l_+,l,v)}{K^2},\qquad
 v_{\mathrm{err}}(x)=\frac{(l-l_0)a_j(l_+,l-1,v)}{K^2}.
\]
In fact $H_i^2\le\min(a_i,a_{i+1},z_i^2/K)$, so for large $H_i$ we have $z_i\ge RH_i$ and $\beta_i\ge H_i/R$. Every affine factor of the raising coefficient is $\gtrsim H_i^2$ and $a_j(l_+,l,v)\asymp \sqrt{a_{i+1}z_{i+1}a_i/z_i}\lesssim z_{i+1}$ on the required translates. Thus $w\asymp\beta_i H_i/R$, and each derivative of the positive factors in the primary variable costs relatively $O(H_i^{-2})$ per order. In $v_{\mathrm{err}}$ use $|l-l_0|\lesssim R$. A derivative on this factor costs at most $O(\beta_i/K)\lesssim(\beta_i/R) H_i^{-1}$ before the other differences. Integration gives the bounds in Lemma~\ref{lem:phase}.

For summation put
\[
 C_1=K/\sqrt{z_2a_2},\quad E_1=C_1+R/\sqrt{z_1},\qquad
 E_i=C_i=K\sqrt{\frac{z_{i+1}}{a_{i+1} z_i a_i}}\quad(i\ge2).
\]
Then $C_i=R/H_i$. By \eqref{eq:windows}, $H_1^2\le a_2$ and $H_i^2\le D_i$ for $i\ge2$, we have
\begin{equation}\label{eq:sphere-cost}
 \frac R{w_i}\sum_{b_i}m_i\lesssim E_i\min(1,H_i),\qquad
 \mathcal C(Q)\lesssim |Q|\prod_i E_i .
\end{equation}
\subsection{The two unitary shifts}\label{sec:scale}
In the unitary model $L_0$ is arbitrary and fixed. A single $E_{j,j+1}$ can change either chain. The same commutator principle separates them because the Casimir increments have different signs.
Work first on $m>0$ and $m=0$ separately. On both set $A_1=m$, $B_1=0$, $u_1=m+1$. For $2\le j\le n$ define
\[
 \begin{array}{lll}
 u_j=A_j-A_{j-1}+1,& P_j=A_j+B_{j-1}+1,& S_j=A_j+B_j+1,\\
 \widetilde u_j=B_j-B_{j-1}+1,& Q_j=B_j+A_{j-1}+1.&
 \end{array}
\]
In particular $P_2=A_2+1$ and $Q_2=B_2+m+1$. Define
\[
 D_{A_j}=\min(u_j,u_{j+1}),\quad
 D_{B_j}=\min(\widetilde u_j,\widetilde u_{j+1}),\quad D_m=\min(u_1,u_2)
\]
for the free entries. For $m=0$ the bottom side is the singleton with $D_m=1$.

In the formulas of Section~\ref{unitary} write $A=A_j$, $B=B_j$ and use $+$ for index $j+1$, $2\le j<n$. In particular the factors in the numerator of $c_B^2$ that come from below at $j=2$ are $B_2$ and $B_2+m$. The four numerator factors of $c_A^2$ are $u_+-1,u_j,Q_++j-1,P_j+j-2$, and those of $c_B^2$ are $\widetilde u_+,\widetilde u_j-1,P_++j-2,Q_j+j-3$.
Evaluate the following scales at $x^0$.
\[
 \begin{split}
 H_m^2&=u_2 Q_2/K,\qquad
 \beta=\sqrt{P_+Q_+}/K,\\
 H_A^2&=\frac{u_+u_jP_j}{K P_+},\qquad
 H_B^2=\frac{\widetilde u_+\widetilde u_jQ_j}{K Q_+},\qquad
 \sigma_i=\beta H_i/R\quad(i=A,B).
 \end{split}
\]
For $m$ use $\beta=1$ and $\sigma_m=H_m/R$. For $i=A,B$ we have
\begin{equation}\label{eq:scales}
 H_i^2\le D_i S_j/K,\qquad H_i\le S_j/R,\qquad
 P_+,Q_+\ge S_j,\qquad \beta\ge H_i/R .
\end{equation}
For example $P_+=S_j+u_+-1\ge\max(u_+,u_j)$ and $P_j\le S_j$. Also $H_m^2\le\min(u_2,Q_2)$. The bottom shift acts on the full signed array even if a fixed translate crosses $m=0$. Cutting at zero adds a term depending on $u_1$ in the summation below.
We freeze each polynomial in Lemma~\ref{lem:phase} on a product and its shifts. The bottom choice is $E_{12}/K$. For the two shifts $e_A,-e_B$ of $E_{j,j+1}$ the Casimir increments are $2A+j,-2B-j+2$. Cancelling the second at $B^0=B_j(x^0)$ gives
\[
 P=\frac{[C_j,E_{j,j+1}]+(2B^0+j-2)E_{j,j+1}}{2K^2}.
\]
For the reversed operator the increments on $e_B,-e_A$ are $2B+j,-2A-j+2$, so $E_{j,j+1}$ and $B^0$ are replaced by the adjoint and $A^0$. Before scalar substitution the first commutator reduces to $\sum_{p\le j}(E_{jp}E_{p,j+1}+E_{p,j+1}E_{jp})$, and the other is its negative adjoint.
Suppose $H_i$ exceeds a sufficiently large constant depending on the word and shift orders. The case $i=A$ has column weights
\[
 w(x)=\frac{A+B^0+j-1}{K^2}c_A(x),\qquad
 v(x)=\frac{B^0-B}{K^2}c_B(x)
\]
for the primary shift $e_A$ and secondary shift $t=-e_B$. For $B$ the primary shift is $e_B$ and secondary $-e_A$. Its weights are $(B+A^0+j-1)c_B(x+e_B)/K^2$ and $(A^0-A)c_A(x-e_A)/K^2$. The bottom shift has no secondary term.
At $j=2$ the lower factors of $c_B(x+e_B)^2$ are $(B+1)(B+m+1)$.
In either higher direction the two adjacent gaps are $\gtrsim H_i^2$, and the corresponding height $S_j$ is at least $RH_i$. For the $A$ primary coefficient the remaining factors satisfy $Q_+\ge S_j\ge H_A^2$ and $P_j\ge u_j\ge H_A^2$. The same lower bounds with the chains exchanged apply for $B$. Thus the primary edges persist on all required fixed translates of valid labels.
Since $|B-B^0|\lesssim R$ and $S_j\gtrsim RH_A$, the primary prefactor is comparable to $S_j/K^2$. Thus
\[
 w^2\asymp \frac{u_+u_jP_jQ_+}{K^4}
 =\frac{\beta^2H_A^2}{R^2}.
\]
For the $B$ shift the numerator becomes $\widetilde u_+\widetilde u_jQ_jP_+$. For the bottom shift $w^2=(u_2-1)Q_2/K^2$ on the original label. Large $H_m$ forces both $u_2,Q_2$ to exceed the fixed translation range. The coefficient uses the signed bottom variable throughout, even on a translate of a window on the zero slice. All scale comparisons are with the frozen values. The relevant positive affine factors are all $\gtrsim H_i^2$, even at the bottom, so each primary derivative costs a relative factor $O(H_i^{-2})$. For the secondary weight, $c_B\lesssim\sqrt{P_+Q_+}$ since $\widetilde u_+\le Q_+$ and $\widetilde u_j,Q_j\le S_j$. Only its denominator depends on $A$ and admissibility is constant along the primary direction. The reverse calculation uses the shifted factors above. Integrating the derivatives and using $H_i\le R$ gives
\begin{equation}\label{eq:diff}
 w\asymp\sigma_i,\quad |\Delta_i^a w|\lesssim_a\sigma_i H_i^{-2a},
 \qquad |\Delta_i^a v|\lesssim_a (\beta/R) H_i^{-2a}.
\end{equation}
For the linear coefficients at a higher shift, each entry of the $j$-corner is bounded by $s_j^*$. Passing to the $(j+1)$-corner changes the extreme eigenvalues from $\alpha,-b'$ to $\alpha+\delta_a,-(b'+\delta_b)$. The new diagonal entry is $\delta_a-\delta_b$. Subtracting its square from the change in the trace of the square and dividing by two gives the squared norm of the joining column above the diagonal,
\[
 \alpha\delta_a+b'\delta_b+\delta_a\delta_b
 \le (s_j^*+\delta_a)(s_j^*+\delta_b).
\]
The factors on the right are bounded by $P_++O(R\omega)$ and $Q_++O(R\omega)$. Each frozen size dominates $RH_i$. Taking the square root and dividing by $K$ costs $O(\beta(1+\omega))$, as does the corner contribution since $S_j\le\sqrt{P_+Q_+}$. The frozen generator term costs $O(S_j/K)$, and the bottom operator $E_{12}/K$ has a constant linear coefficient. The quadratic coefficients are bounded, so Lemma~\ref{lem:phase} applies.
To sum \eqref{eq:rectangle} put
\[
 E_{A_j}=R/H_{A_j},\qquad E_{B_j}=R/H_{B_j},\qquad
 E_m=K/\sqrt{u_2 Q_2}+R/\sqrt{u_1}.
\]
On a rectangle these scales are comparable across all products by the gap and height bounds. For each higher direction, $H_i^2\le D_i$ by \eqref{eq:scales} and $S_j\le K$. Thus its factor in \eqref{eq:rectangle} is bounded by $2\min(R,R/H_i)$, even for small $H_i$. At the bottom,
\[
 R/\sqrt{D_m}+R/H_m
 \le R/\sqrt{u_1}+R/\sqrt{u_2}+K/\sqrt{u_2Q_2}
 \le 2E_m,
\]
since $Q_2\le K$. This also covers $m=0$, with $u_1=D_m=1$. Substitution in \eqref{eq:rectangle} proves
\begin{equation}\label{eq:unitary-cost}
 \mathcal C(Q)\lesssim |Q|\prod_i E_i.
\end{equation}
In any higher direction the factor $E_i$ can be reduced to $O(E_i\min(1,H_i))$. The implicit constants are uniform in $a,b$ for fixed $n,L_0$. For $m<0$ use the reflected labels and exchanged endpoints. In dimension $n=2$ only the bottom factor is present.
\section{First moments and the universal power}\label{sec:means}
A square root separates the mean problem from the individual one. In the first moment each internal gap will have exponent $-1/2$, which is summable. Passing directly to the second moment would double that exponent.

\subsection{Real combinations and congruence classes}\label{sec:real}
On the sphere we use the conjugates of the positive-slice packets on the negative slice. Conjugation preserves $\cN$ because the orbit of the spherical highest vector is closed under conjugation. On the zero slice the basis functions and the cosine coefficients are real. In either model a conjugate orthogonal pair $u,Ju$ yields the two real vectors
\[
 (u+Ju)/\sqrt2,\qquad (u-Ju)/(\ii\sqrt2).
\]
The triangle inequality bounds the change in either the first or the second moment by a constant factor. In the unitary model conjugation exchanges the two bidegrees and their coherent orbits. We describe its action within a balanced bidegree, where it also acts on the zero slice.
On this module $J$ acts by pointwise complex conjugation. It commutes with the compact group action, sends $E_{pq}$ to $-E_{qp}$ under conjugation, and sends a pattern line to the one indexed by $\iota x=(-m,B_2,A_2,\ldots)$. This follows from $JT_jJ=-T_j$, $JC_jJ=C_j$ and simple joint lines. The coherent orbit is invariant under $J$ by exchanging the first and last coordinates of the initial vector. Hence $\cN(Ju)=\cN(u)$.

Write $J\xi_x=\zeta_x\xi_{\iota x}$. On every legal edge of the raising matrices the two positive matrix entries and the negative adjoint identity force $\zeta_y=-\zeta_x$ for adjacent labels. The graph is connected, since one can move $m$ to zero and then decrease $A_2,B_2,A_3,B_3,\ldots$ in order to zero. A common phase of the basis can therefore be chosen so that
\[
 \zeta_x=(-1)^{m+\sum_{j=2}^{n-1}(A_j+B_j)} .
\]
We use the packets on $m>0$ and their conjugates on $m<0$. On $m=0$ we multiply the coefficients by $(-1)^{\sum_{j=2}^{n-1} B_j}$. On an arithmetic progression this translates the Fourier angle by $L_0\pi$ up to a constant phase. It permutes the even grid in \eqref{eq:transfer}, so all grid estimates apply after this change. With the same partitions and windows on the two chains, $J$ interchanges the packet factors, including their residue classes. A fixed product is real, and the paired products admit the two combinations above.

\subsection{A common summation argument}
For $a\ne b$ write $V_{a,b}=\mathcal H_{a,b}\oplus\mathcal H_{b,a}$, and for $a=b$ use a single copy. Denote by $\cN_\oplus$ the sum of the orbit norms of the orthogonal components, one for each distinct bidegree.
\begin{proposition}\label{prop:means}
There is a real orthonormal basis of the spherical degree $k$ with $\sum_u\cN(u)\lesssim_d K^{d-1}$, $K=k+1$.
For every fixed finite diagonal unitary group $\Gamma$ the invariant space $V_{a,b}^\Gamma$ has a real orthonormal basis satisfying
\[
 \sum_u\cN_\oplus(u)\lesssim_{n,\Gamma}K^{2n-3},
 \qquad K=a+b+1 .
\]
\end{proposition}
\begin{proof}
For a unitary bidegree we take $L_0$ to be the exponent of $\Gamma$. The diagonal weights are the successive differences of $0,m,A_2-B_2,\ldots,A_n-B_n$. Consequently every packet with specified residues belongs to one character. Keeping the trivial characters and applying Section~\ref{sec:real} gives the required real invariant basis once we bound the unrestricted first moment. It suffices in both models to estimate the positive and zero slices, exchanging the endpoints of the unitary chains for the negative slice.

By Cauchy--Schwarz and \eqref{eq:sphere-cost} or \eqref{eq:unitary-cost}, on each rectangle
\[
 \sum_{u\text{ in } Q}\cN(u)\lesssim |Q|\prod_i E_i^{1/2}.
\]
In each increasing chain in Section~\ref{sec:rectangles} write $Z_i=1+y_i$ and $M_i=K(d_i d_{i+1})^{-1/4} Z_i^{-1/2}$. To see why $E_i^{1/2}\lesssim M_i$, take $F_j,F_{j+1}$ to be $z_i,z_{i+1}$ in the spherical chain and the corresponding consecutive $P$ or $Q$ values in the unitary chains. For a higher direction the ratio of $E_i^{1/2}$ to $M_i$ is
\[
 K^{-1/2}(F_{j+1}/F_j)^{1/4} Z_i^{1/2}\le1,
\]
since $F_j\ge Z_i$ and $F_{j+1}\le K$. At the bottom use $E_m=E_1$, $u_1=z_1$, $u_2=a_2$ and $Q_2=z_2$ in the spherical case. Then in both models $Z_1=d_1=u_1$, $d_2=u_2$ and $Q_2\ge u_1$, so for $m>0$
\[
 \sqrt{E_m}\le \frac{\sqrt K}{(u_2 Q_2)^{1/4}}+\frac{K^{1/4}}{u_1^{1/4}}
 \le 2 M_1 .
\]
The singleton $m=0$ contributes a factor $O(\sqrt K)$ and leaves one fewer free entry.

Since the weights are comparable throughout a rectangle, expanding its cardinality reduces the sum to one over labels. For a chain with $p\ge1$ free entries and upper endpoint $T$, the remaining factor after extracting $K^p$ satisfies
\[
 \sum_{0\le y_1\le\cdots\le y_p\le T}
 \frac{\prod_{i=1}^{p}(y_i+1)^{-1/2}
             \prod_{i=1}^{p-1}(y_{i+1}-y_i+1)^{-1/2}}
 {(y_1+1)^{1/4}(T-y_p+1)^{1/4}}\lesssim_p 1 .
\]
The estimate follows from the elementary convolution bound obtained by splitting at the midpoint,
\[
 \sum_{x=0}^y(x+1)^{-\alpha}(y-x+1)^{-\beta}
 \lesssim_{\alpha,\beta}(1+y)^{1-\alpha-\beta},
 \qquad 0<\alpha,\beta<1.
\]
Successive applications with $(\alpha,\beta)=(3/4,1/2)$ and a last one with $(3/4,1/4)$ give the required bound independently of $T$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{globalpower}]
Corollary~\ref{univ} gives the universal lower bound. For sharpness it suffices to take $S^d$. By Lemma~\ref{frame}, \eqref{eq:sphere-coherent} and Proposition~\ref{prop:means}, the sum of $L^1$ norms in degree $k$ is $O(K^{3(d-1)/4})$. Interpolation with $L^2$ followed by concavity of $s^{2\delta_p}$ gives a mean of order at most $K^{-(d-1)\delta_p/2}$ for $1\le p\le2$. The last degree in a prefix of length $N$ has $K\asymp N^{1/d}$. Summing the upper bounds through that entire degree proves sharpness.
\end{proof}
\section{Individual estimates near the walls of the label polytopes}\label{sec:individual}
We now seek $\sum_u\cN(u)^2\lesssim D$. By Lemma~\ref{haar} this puts a uniform bound on the orbit norm of every member of a suitable real basis. Two losses can occur in the sum of the rectangle estimates. Adjacent labels can nearly coincide, or their sizes can be far apart. In the first case a nonnegative difference of actions occupies a smaller volume than the separate action estimates predict. In the second case a rotation before separation of the two steps supplies an extra angular constraint. We first carry out these refinements for the orthogonal chain, with $M=M_0$.
\subsection{An adjacent gap and the position volume}
For $2\le i\le\nu$, a small relative gap $\rho_i=a_i/z_i$ improves the last bound of \eqref{eq:sphere-cost} by a factor $C\sqrt{\rho_i}$. The relevant observable is the difference of adjacent Casimirs,
\[
 G=\mathsf C_{i+1}-\mathsf C_i=\sum_{h\le i}H_{h,i+1}^2,\qquad
 G(x)=x_i(x_i+i-1)-x_{i-1}(x_{i-1}+i-2).
\]
Here $\mathsf C_2=H_{12}^2$. The classical square root is
$s(g)=k(\sum_{h\le i}\mu_{h,i+1}^2)^{1/2}$. At the representative $t=\sqrt{G(x^0)}\lesssim\sqrt{z_i a_i}$, and on the window
\[
 |G(x)-t^2|\lesssim z_i\sqrt{a_i}\lesssim R(t+R).
\]
Both relevant widths are $O(\sqrt{a_i})$ and $G(x^0)\gtrsim z_i a_i$ if $a_i\ge2$. For $a_i=1$ use $z_i\le K$. Thus \eqref{eq:grid} holds with the extra term $(|s-t|/R)^{2M}$. This follows from the proof of Lemma~\ref{lem:position} with $G$ and $E=(G-t^2)/(R(t+R))$, since each unscaled mean before squaring has modulus at most $s$.

The event $|\ell(g)-x^0|\le \Lambda R$, $|s(g)-t|\le \Lambda R$ has measure at most
\[
 C \Lambda^{\nu+1} R^\nu D^{-1}\left(\sqrt{a_i/z_i}+R/z_i\right).
\]
The law of the classical labels has density $O(D^{-1})$ by Lemma~\ref{lem:position}. Integration in the coordinates other than $\ell_i$ costs volume $O((\Lambda R)^{\nu-1})$. We have $s^2=\ell_i^2-\ell_{i-1}^2$. If $z_i$ at the representative is larger than a sufficiently large multiple of $\Lambda R$, the derivative of $s^2$ in $\ell_i$ is comparable to $z_i$ and the allowed interval in $s^2$ has length $O(\Lambda R(t+\Lambda R))$. Otherwise the full width $O(\Lambda R)$ is $O(\Lambda^2R^2/z_i)$. This proves the estimate.

Retain the factor $\min(1,H_{i-1})$ in \eqref{eq:sphere-cost}. Since $H_{i-1}^2\lesssim z_i a_i/K$ also at $i=2$, its product with the parenthesis in the volume estimate is $O(\sqrt{\rho_i})$. Summing the shells as in \eqref{eq:transfer} proves the assertion.

\subsection{A jump in scale saves frequency volume}
For $2\le i\le\nu$ the ratio $\tau=z_i/z_{i+1}$ gives a second improvement of \eqref{eq:sphere-cost}, this time by a factor $C\tau^{1/4}$. It suffices to work on rectangles where $\tau\le1/8$ throughout, since all ratios are comparable. Then
\[
 a_{i+1}\asymp z_{i+1},\qquad D_i=a_i,\qquad
 H_i^2\asymp z_i a_i/K\le\tau a_i .
\]
When $a_i$ is bounded in terms of $M$ use the factor $\min(1,H_i)\lesssim_M\sqrt\tau$ of \eqref{eq:sphere-cost}. Otherwise we may assume that $a_i$ is sufficiently large on the rectangle for all required primary shifts.

\smallskip\noindent\emph{The rotation before the commutator.}\enspace
Put $j=i+1$, $h=H_{j,j+1}=-\ii J_j$, $\xi(g)=k\mu_{j,j+1}$ and $A=a_j(l_+,l,v)$ at the product representative, using Section~\ref{roundmat}. Here $l_+=x_{i+1}^0$. The tridiagonal action of $h$ and its classical mean $\xi$ control the same Fourier coefficient.
\begin{lemma}\label{lem:rotation}
Write $\gamma=a_i^{-1/2}+b_i^{-1}$ and $\delta=R/A+\gamma$. At each grid point
\[
 \int_G \left|\frac{\sin\theta_i+\xi(g)/(2A)}{\delta}\right|^{2M}
             |F_g(\theta)|^2\,dg\lesssim D^{-1}.
\]
\end{lemma}
\begin{proof}
The raising coefficient $a=a_j$ satisfies $A\asymp z_{i+1}\sqrt{a_i/z_i}$ at the representative since $l_+-l\asymp z_{i+1}$.
Throughout the support extended by $O_M(1)$ primary steps,
\[
 |a-A|\lesssim A/\sqrt{a_i},\qquad
 |\Delta_i^s a|\lesssim_s A a_i^{-s}\quad (s\ge1)
\]
for the required orders, also for the lowering translate. In fact $l,v$ move by $O(\sqrt{a_i})$ and $l_+$ by $O(\sqrt{a_{i+1}})$, or is fixed. Each factor of size comparable to $z_{i+1}$ changes relatively by $O(z_{i+1}^{-1/2})$. The other factors have size at least comparable to $a_i$ and relative change $O(a_i^{-1/2})$. Differentiation in $l$ and integration prove the difference estimates. The two gaps ensure that all primary edges used here exist.

For the test vector $b(y)=e^{\ii y\cdot\theta}\prod W_j(y_j)/\sqrt B$ we have $F_g=\langle v_g,b\rangle$. Put $\lambda=-2A\sin\theta_i$. The row action is $-\ii (a(y-e_i)T_--a(y)T_+)$, giving exactly $\lambda$ on the exponential when both coefficients are $A$. We have
\[
 \|(h-\lambda)^n b\|_2\lesssim_M(A\gamma)^n,\qquad 0\le n\le M.
\]
To see this, remove the exponential after each application. The new operator consists of constant multiples of $A$ times first differences and coefficient errors times shifts. The $s$-th differences of these errors are $O_M(A\gamma^{s+1})$, using $a_i^{-s}\le\gamma^{s+1}$ for $s\ge1$. By the discrete product rule the $s$-th primary differences of the envelope after $n$ applications are bounded by $C_M A^n\gamma^{s+n}/\sqrt B$ for $s+n\le M$. The initial envelope satisfies this by the window bounds. Its enlarged support has $O_M(B)$ sites.

Self-adjointness gives the exact identity
\[
 (\lambda-\xi)^M F_g =
 \sum_{n=0}^M \binom{M}{n}
 \big\langle (h-\xi)^{M-n}v_g,(\lambda-h)^n b\big\rangle .
\]
In every term the second vector is independent of $g$. The unweighted estimate of Lemma~\ref{lem:position}, with the powers of $K$ restored, bounds each $L^2(dg)$ norm by $C_M D^{-1/2}R^{M-n}(A\gamma)^n$. Division by $(2A\delta)^M$ gives the normalized estimate.
\end{proof}

\begin{lemma}[The exceptional angular set]\label{lem:orbit}
For any event $\Omega$ specified by the classical labels alone, any fixed $A>0$ and $0<c\le1/2$,
\[
 \left|\Omega\cap\left\{g:\left||\xi(g)/(2A)|-1\right|\le c^2\right\}\right|
 \lesssim c\,|\Omega|.
\]
\end{lemma}
\begin{proof}
We average along a circle that fixes the classical labels while varying the matrix entry in the angular constraint. This allows the amplitude of the oscillation to depend on the orbit point.
Let $P$ be the skew matrix of the first $j$ coordinates of $\mu=u\wedge v$. For $q=(\sum_{a<b\le j}\mu_{ab}^2)^{1/2}>0$ we take $B_t(g)=\exp(tP/q)$ on this corner and identity outside. At $q=0$ use identity. The latter case has measure zero, since the first two projected Haar columns are linearly independent almost surely for $j\ge3$ (equivalently start with two independent Gaussian columns). The resulting flow is $F_t(g)=B_t(g)g$.

For $B_0'\in \mathrm{SO}(j)$ acting on the corner, $F_t(B_0'g)=B_0'F_t(g)$ by equivariance. Average a test function of $F_t(g)$ first over left multiplication by $B_0'$. Right invariance of Haar on $\mathrm{SO}(j)$ replaces $B_0'B_t(g)$ by $B_0'$ for each fixed $g$. This proves that $F_t$ preserves Haar. The corner $P$ is unchanged, and higher corners are orthogonally conjugated. Thus every label, including the signed first one, is fixed.

The vector $(\mu_{a,j+1})_{a\le j}$ belongs to the plane spanned by the projections of $u,v$, the image of $P$. There $P/q$ is rotation by a right angle. Consequently $\xi(F_t(g))/(2A)$ is of the form $B_*\sin(t+\phi)$ for a fixed amplitude $B_*\ge0$ depending on $g$. The proportion with $||B_*\sin(t+\phi)|-1|\le c^2$ is $O(c)$ uniformly. For $B_*<1/2$ it vanishes. Otherwise the allowed sine values comprise at most two intervals of length $O(c^2)$ and the arcsine density has integrable inverse square-root endpoints. Average over $0\le t\le2\pi$ to conclude.
\end{proof}

\smallskip\noindent\emph{Intersection with the angular grid.}\enspace
We add the term in Lemma~\ref{lem:rotation} to $\cW_0$ and choose $c=\tau^{1/4}$ once on $Q$. We may take $c\le1/2$, treating larger values by the basic bound. On a shell $\mathcal W^{1/(2M)}\le \Lambda$ take $\Omega=\{|\ell-x^0|\le \Lambda R\}$. In all other directions use $O(\Lambda m_j)$ uniformly in their phases. On the exceptional set in Lemma~\ref{lem:orbit} use the original $O(\Lambda m_i)$ bound. Its integral gains the factor $c$.

On its complement the restriction $|\sin\theta_i+\xi/(2A)|\le \Lambda\delta$ permits at most $C(1+b_i \Lambda\delta/c)$ grid points. For $\Lambda\delta<c^2/2$ invert the sine on its monotone pieces, where the derivative has magnitude at least a constant times $c$ on the allowed set. For larger tolerances the global $O(\sqrt{\Lambda\delta})$ length bound is $O(\Lambda\delta/c)$. The number of interval components is bounded. Thus after dyadic summation the $i$-th angular factor $m_i$ may be replaced by
\[
 C\left(c\,m_i+1+b_i\delta/c\right).
\]
In this expression $\delta$ depends on the product. Uniformly $H_i R/A\lesssim \tau$, $H_i/\sqrt{a_i}\lesssim\sqrt\tau$ and $H_i N_i/w_i\lesssim\sqrt\tau$. Therefore
\[
 \frac R{w_i}\sum_{b_i}\left(1+b_i\delta/c\right)
 \lesssim \frac R{H_i}
 \left(\sqrt\tau+\frac{\tau+\sqrt\tau}{c}\right)
 \lesssim E_i\tau^{1/4}.
\]
In the side sum one can use a common value of $H_i$ up to fixed factors by comparability throughout $Q$. The bound holds with the other blocks fixed. Together with \eqref{eq:sphere-cost} this proves the second saving.

\subsection{Summation on the spherical chain}
For $\nu\ge2$ write $\tau_i=z_i/z_{i+1}$ and $\rho_i=a_i/z_i$. For each $2\le i\le\nu$ we obtained two bounds for the same quantity $\mathcal C(Q)$. Their geometric mean and $\rho_i\le1$ give the bound
\[
 C |Q|\prod_i E_i\prod_{i=2}^{\nu}(\rho_i\tau_i)^\epsilon,
 \qquad \epsilon=1/(8(\nu-1)).
\]
Replace $|Q|$ by the sum over its labels. These form the ordered chain $1\le z_1\le\cdots\le z_\nu\le K$. After removing $K^\nu$, the product of costs and gains is bounded by
\[
 \left(\frac1{z_2}+\frac1{\sqrt{K z_1}}\right)
 \prod_{i=2}^\nu\frac{\tau_i^\epsilon}{z_i\,\rho_i^{1-\epsilon}}
 \cdot \rho_{\nu+1}^{-1/2},
 \qquad \rho_{\nu+1}=\frac{K-z_\nu+1}{K}.
\]
Indeed $C_1/K=1/(z_2\sqrt{\rho_2})$ and $C_i/K=1/(z_i\sqrt{\rho_i\rho_{i+1}})$ for $i\ge2$. The extra bottom term has been enlarged using $\rho_2\le1$.

First sum the parenthesis times $\rho_2^{-1+\epsilon}$ in $z_1$. On $z_1\le z_2/2$ the gap factor is bounded and $\sum_{z_1\le z_2} (K z_1)^{-1/2}\lesssim1$. Above the midpoint the parenthesis is $O(1/z_2)$ and the gap singularity is integrable. Each next sum costs a bounded factor because
\[
 \sum_{z=1}^Y \frac1z\left(\frac zY\right)^\epsilon
        \left(\frac{Y-z+1}{Y}\right)^{-1+\epsilon}
 \lesssim_\epsilon 1 ,
\]
again splitting at $Y/2$. This includes the weaker final exponent $-1/2$. For $\nu=1$ the original sum of $E_1=R/\sqrt{K-z_1+1}+R/\sqrt{z_1}$ is $O(K)$ directly. Thus the sum of the squared orbit norms is $O(K^\nu)=O(D)$.
We turn to the balanced unitary module, where $a=b=\kappa$, $K=2\kappa+1$, $\nu=2n-3$ and $L_0=1$. The shifts now act on two chains. We keep $A_1=m$, $B_1=0$ on $m\ge0$, and retain the signed first label on the classical orbit. Each of the next two estimates improves \eqref{eq:unitary-cost} for the same family of packets.
\subsection{An estimate for a nonnegative difference of actions}\label{sec:gap}
For $2\le j<n$, either gap $\Delta=A_j-A_{j-1}$ or $\Delta=B_j-B_{j-1}$ has a classical counterpart given by the same affine expression, with signed $M_{11}$ in place of $A_1$ and zero in place of $B_1$. We set $d_0=1+\Delta(x^0)$. Thus $\Delta(g)\ge0$ on the entire group, including negative values of the bottom label. We assume $S_l(x^0)\ge\eta K$ with $0<\eta\le1$ for $l\in I=\{j-1,j\}\cap[2,n-1]$. The product supports give $|\Delta(x)-\Delta(x^0)|\lesssim\sqrt{d_0}$ since both incident widths satisfy this bound. This includes $j=2$.

\begin{proposition}\label{prop:gap}
For any fixed test vector $b$ with $|x-x^0|\lesssim R$ and $|\Delta(x)-\Delta_0|\lesssim\sqrt{d_0}$ on its support, where $\Delta_0=\Delta(x^0)$,
\begin{equation}\label{eq:gap}
 \int |\Delta(g)-\Delta_0|^2|\langle v_g,b\rangle|^2\dd g
 \lesssim \eta^{-3} d_0\,D^{-1}\|b\|_2^2 .
\end{equation}
Consequently \eqref{eq:unitary-cost} may be multiplied by $C\eta^{-3/2}\sqrt{d_0/K}$ if the height condition holds throughout $Q$.
\end{proposition}
\begin{proof}
The generators in this calculation are unscaled. We write $F=\langle v_g,b\rangle$, $B_0=D^{-1/2}\|b\|_2$ and denote by $\widehat s_l,\widehat\Delta$ the diagonal operators for the indicated labels. Let $M_l$ be the $l$-corner of $M(g)$ padded with zeros, $\Pi_l$ its coordinate projection and
\[
 \mathcal L_g(X)=d\pi(X)-\operatorname{tr}(M(g)X)I,\qquad
 U_{pq}=E_{pq}-M(g)_{qp}I.
\]
Here $\pi$ is the unitary action and $d\pi$ its complex-linear extension. We want to isolate a linear fluctuation of the gap so that its variance reflects the size of the gap itself. The quadratic Casimir permits this step by expansion about the classical value $s=s_l^*>0$. Writing $t=t_l^*$ and $V_l=2\sum_{p,q\le l} U_{pq}U_{qp}-(\sum_{p\le l} U_{pp})^2$, the identity $Z_l=\widehat s_l^2+2(l-1)\widehat s_l$ gives
\begin{equation}\label{eq:sqrt}
 \widehat s_l-s=
 \mathcal L_g\big((2M_l-t\Pi_l)/s\big)
 +\frac{V_l-2(l-1)\widehat s_l-(\widehat s_l-s)^2}{2s}.
\end{equation}
On $s_l^*\ge\eta K/8$ for all $l\in I$, the last fraction paired on $v_g$ against $b$ has $L^2(\dd g)$ norm $O(\eta^{-1}B_0)$. Before division the quadratic words cost $K^2 R^{-2}B_0=K B_0$ by \eqref{eq:test}. Move the diagonal factors to the fixed test, splitting $\widehat s_l-s$ at $s_l(x^0)$ and using the fourth position moment for its varying scalar. This also costs $O(K B_0)$. Combining \eqref{eq:sqrt} with the exact trace identities gives on this region
\[
 \widehat\Delta-\Delta(g)=\mathcal L_g(X_g)+\mathcal E_g,\qquad
 \|\langle\mathcal E_g v_g,b\rangle\|_{L^2(\mathrm{region})}\lesssim\eta^{-1}B_0 .
\]
Here $X_g$ is the Hermitian matrix differential of the classical expression for $\Delta$ in $M$, using $(s_l^*\pm t_l^*)/2$. Also $\|(\widehat\Delta-\Delta_0)b\|\lesssim\sqrt{d_0}\|b\|$.
Explicitly the row contributions are
$\tfrac12((2M_l-t_l^*\Pi_l)/s_l^*\pm\Pi_l)$ for the two actions.
At the bottom the differential for $A_1$ is $\Pi_1$, and that for $B_1$ is zero.

\smallskip\noindent\emph{A bound for the moving linear term.}\enspace
In the Hilbert--Schmidt metric on $\mathrm{U}(n)$, along $g\exp(tY)$ for unit skew-Hermitian $Y$, the first two derivatives of $M$ are $O(K)$. Each $s_l^*$ is globally $O(K)$-Lipschitz by the eigenvalue formulas. Differentiating $s^2=2\operatorname{tr} M_l^2-(t_l^*)^2$ and using $\|M_l\|_{\mathrm{HS}}\le s$ gives $|s'|\lesssim K$ and $|s''|\lesssim K^2/s$. On a path of length $c\eta$ starting in the region the chart bounds therefore give $|\Delta'|\lesssim K$, $|\Delta''|\lesssim K/\eta$. Nonnegativity and the quadratic Taylor upper bound in the direction opposite to the derivative imply
\[
 |\nabla\Delta|^2\lesssim K\Delta/\eta .
\]
The required step has length $|\Delta'|\eta/(C K)$ with $C$ large.

Let $D_a$ run over derivatives along right multiplication by exponentials of the skew matrices $(e_{pq}-e_{qp})/\sqrt2$ and $\ii (e_{pq}+e_{qp})/\sqrt2$, $p<q$. Put $\mathcal D_0=\sum_a D_a^2$ and $\Gamma(F)=\sum_a |D_a F|^2$. For $\lambda=(\kappa,0,\ldots,0,-\kappa)$ and $Y=g^* X_g g$ one has
\[
 |\nabla\Delta|^2=2\sum_{p<q}(\lambda_p-\lambda_q)^2|Y_{qp}|^2,\qquad
 \Gamma(F)=\sum_{p<q}|\langle \pi(g)E_{qp}v_0,b\rangle|^2 .
\]
The first formula follows by differentiating the matrix orbit. The second uses $E_{pq}v_0=0$ for $p<q$. Diagonal terms in $\mathcal L_g$ cancel. By the commutator identity $\|E_{qp}v_0\|^2=\lambda_p-\lambda_q$, so nonzero terms have weight difference at least $\kappa$. Consequently
\begin{equation}\label{eq:grad}
 |\langle\mathcal L_g(X_g)v_g,b\rangle|^2
 \le\frac{|\nabla\Delta|^2}{2\kappa^2}\Gamma(F)
 \lesssim \frac{\Delta}{\eta \kappa}\Gamma(F).
\end{equation}

\smallskip\noindent\emph{Absorption with one cutoff.}\enspace
Let $0\le\chi\le1$ be a product of smooth cutoffs of $s_l^*/(\eta K)$, supported above $1/8$ and equal to one above $1/4$ in each variable. Then $h=\chi\Delta$ extends smoothly by zero and $|\mathcal D_0 h|\lesssim K\eta^{-2}$. Indeed the first and second derivatives of $\chi$ are $O(\eta^{-1})$ and $O(\eta^{-2})$ on the chart, while $\Delta=O(K)$. On $F$ one has $\mathcal D_0 F=-2(n-1)\kappa F$ since the operator on $v_0$ is $-C_n+\sum_p E_{pp}^2$. The Haar derivatives are skew-adjoint. Integrating the product rule for $|F|^2$ against $h$ gives
\[
 \int h\Gamma(F)\dd g=2(n-1)\kappa\int h|F|^2\dd g+
 \tfrac12\int(\mathcal D_0 h)|F|^2\dd g .
\]
Thus $Z^2=\int\chi|\Delta-\Delta_0|^2|F|^2\dd g$ satisfies
\[
 Z^2\lesssim (d_0+\eta^{-2})B_0^2+\eta^{-1}\int \chi\Delta|F|^2\dd g+
 \eta^{-3} B_0^2
 \lesssim\eta^{-3}d_0 B_0^2+\eta^{-1}Z B_0 .
\]
This uses \eqref{eq:grad} with the same cutoff in both integrals. Young's inequality absorbs the last term. If $\eta K\ge2$ then off $\{\chi=1\}$ some $l$ satisfies $s_l^*\le\eta K/4$ whereas $s_l(x^0)=S_l(x^0)-1\ge\eta K/2$. Hence $|\ell-x^0|\gtrsim\eta K$. Affinity of $\Delta$ in labels and the fourth moment of \eqref{eq:test} bound the missing contribution by $O(\eta^{-2}B_0^2)$. If $\eta K<2$ the second moment suffices globally. This proves \eqref{eq:gap}.

\smallskip\noindent\emph{Return to the common cost.}\enspace
Add $\eta^3|\Delta-\Delta_0|^2/d_0$ to $\cW_0$ in \eqref{eq:transfer}. On the original shells the angular count is unchanged. For position integrate in the gap coordinate, a change of determinant of absolute value one. The other $\nu-1$ widths are $O(\Lambda R)$. The needed integral is
\[
 \int_{\mathbb R}\frac{\dd t}{\Lambda^{2M_0}+\eta^3(t-\Delta_0)^2/d_0}
 =\pi \Lambda^{-M_0}\eta^{-3/2}\sqrt{d_0}.
\]
Lemma~\ref{lem:position} supplies the density $O_n(D^{-1})$ on the full signed polytope, also when the test lies on the zero slice. Thus each shell costs at most $C \Lambda^{2\nu-1-M_0}R^{\nu-1}\eta^{-3/2}\sqrt{d_0}\prod_i m_i$. As $\sum_{\Lambda\ \text{dyadic}}\Lambda^{2\nu-1-M_0}<\infty$, the bound gains the indicated factor, which is comparable across the rectangle.
\end{proof}

\subsection{A two-angle estimate at a jump of scale}\label{sec:jump}
At a fixed row $2\le j<n$, the two shifts of $E_{j,j+1}$ contribute to a single complex amplitude. Holding one angle fixed will restrict the other to an arc. With $+$ denoting $j+1$, the scales are
\[
 \tau=\sqrt{S_j/S_+},\qquad \Xi=R\sqrt{P_+Q_+}/S_j,\qquad d_*=\sqrt{S_j/K}.
\]
\begin{proposition}\label{prop:jump}
The bound \eqref{eq:unitary-cost} can be multiplied by $C\tau$.
\end{proposition}
\begin{proof}
We have $d_*\le\tau$ and $\Xi\tau\ge R$ since $P_+Q_+=S_j S_++(u_+-1)(\widetilde u_+-1)$. If either $H_A$ or $H_B$ is at most a sufficiently large fixed multiple of $\tau$, the side cap following \eqref{eq:unitary-cost} suffices. Otherwise $H_i^2\le D_i d_*^2$ forces both $D_i$ large, even if the $H_i$ remain bounded. This reduction can be made on the rectangle by comparability. All shifts of size one needed in this row are valid.

For $E=E_{j,j+1}$ we evaluate $c_A^0,c_B^0$ at the product representative and introduce
\[
 \lambda=c_A^0 e^{-\ii \theta_A}+c_B^0 e^{\ii \theta_B},\qquad
 \xi(g)=\langle E v_g,v_g\rangle,\qquad
 \delta=\tau+H_A/b_A+H_B/b_B .
\]
Then $c_i^0\asymp\Xi H_i$. On the product and its one-step translates,
\begin{equation}\label{eq:variation}
 |c_i(x)-c_i^0|\lesssim \Xi d_* .
\end{equation}
For $c_A$ the four numerator factors have variations bounded by a constant times their square roots. For $u_j,u_+$ this follows from both incident widths. For $P_j,Q_+$ each contributing coordinate is nonnegative, with variation bounded by the square root of one plus itself, also for the bottom. Each factor is $\gtrsim D_A$. Both denominator factors are comparable to $S_j$ and vary by $O(\sqrt{S_j})$. Thus the relative variation is $O(D_A^{-1/2})$. Multiply by $\Xi H_A$ and use \eqref{eq:scales}. For $c_B$ use the same argument with $D_B$, including the two lower factors $B_2$ and $B_2+m$ when $j=2$.

Since $b_\theta(x)$ contains $e^{\ii x\cdot\theta}$, applying $E^*$ evaluates the test at $x+e_A$ and $x-e_B$ with the two column coefficients at $x$. By \eqref{eq:variation} and the first differences of the two windows,
\[
 \|(E^*-\bar\lambda)b_\theta\|_2
   \lesssim \Xi(d_*+H_A/b_A+H_B/b_B)\lesssim\Xi\delta.
\]
The term is a fixed test. Schur and the centered one-letter estimate give
\[
 \|(\lambda-\xi)F_g(\theta)\|_{L^2(\dd g)}
 \lesssim D^{-1/2}(\Xi\delta+R)\lesssim D^{-1/2}\Xi\delta .
\]
Thus we can use $\cW=\cW_0+|\lambda-\xi|^2/(\Xi\delta)^2$ in \eqref{eq:transfer}. On its dyadic shell at $\Lambda$ the tolerance is $\Lambda^{M_0}\Xi\delta$. At fixed $\theta_B$ the possible $A$ angles lie in the intersection of a circle of radius $c_A^0$ with a disk of that tolerance. The count is at most
\[
 C(1+b_A \Lambda^{M_0}\delta/H_A).
\]
For tolerance below half the radius use the chord length of the arc, and otherwise use the whole circle. In the other $\nu-1$ directions retain $C \Lambda m_i$. The position factor is $C(\Lambda R)^\nu/D$. Even with the larger tolerance the dyadic series converges because $2\nu-1-M_0<0$. The cost of the product is at most
\[
 C R^\nu\prod_{i\ne A}m_i\left(1+\frac{b_A}{H_A}
                  (\tau+H_A/b_A+H_B/b_B)\right).
\]
Now $N_i\lesssim d_* w_i/H_i$ in the two directions of this row. Moreover
\[
 \sum_{b_B}m_B H_B/b_B
 \le N_B+H_B\sum_{b_B}1/b_B
 \lesssim N_B+H_B(1+w_B/D_B)\lesssim\tau w_B/H_B .
\]
The last comparison uses $w_B\gtrsim D_B$ and $H_B^2/D_B\le d_*^2$. More explicitly, summation first in $A$ and then in $B$ gives, up to a constant,
\[
 \left(2N_A+\frac{\tau w_A}{H_A}\right)\sum_{b_B}m_B+
 \frac{w_A}{H_A}\sum_{b_B}m_B H_B/b_B .
\]
Since $\sum_{b_B}m_B\lesssim w_B/H_B$, this costs $O(\tau w_Aw_B/(H_AH_B))$. Summing the other sides as in \eqref{eq:rectangle} proves the assertion.
\end{proof}

\subsection{Summability without logarithms}\label{sec:summability}
First suppose $n\ge3$ and put
\[
 \eta=S_2/K,\qquad g_*=\frac{1}{K}\min_{2\le j<n}\{u_j,\widetilde u_j\},\qquad
 \gamma=\frac{1}{2(n-2)}.
\]
These quantities may be read at a rectangle representative. For lower bounds on heights use a sufficiently small fixed multiple of $\eta$. The geometric mean of the $n-2$ bounds in Proposition~\ref{prop:jump} saves $\eta^\gamma$ since $S_n=K$. Applying Proposition~\ref{prop:gap} to a minimizing gap saves $g_*^{1/2}\eta^{-3/2}$ up to a constant. These estimates concern the same rectangle and packets. Hence
\begin{equation}\label{eq:save}
 \mathcal C(Q)\lesssim |Q|\prod_i E_i\,
 \min(\eta^\gamma,g_*^{1/2}\eta^{-3/2})
 \le C |Q|\prod_i E_i\,g_*^\epsilon,\qquad
 \epsilon=\frac{\gamma}{2\gamma+3}.
\end{equation}
Indeed $\prod_{j=2}^{n-1}\sqrt{S_j/S_{j+1}}=\sqrt{\eta}$. The final weights on the two bounds are $3/(2\gamma+3)$ and $2\gamma/(2\gamma+3)$, respectively. They cancel the power of $\eta$ and give $\epsilon=1/(6n-10)$.

\begin{proposition}\label{prop:sum}
For fixed $n\ge2$, $a=b=\kappa$ and $L_0=1$, the rectangles in the nonnegative slices of the construction satisfy
\[
  \sum_{Q\ \mathrm{in}\ m\ge0}\mathcal C(Q)\lesssim_n K^\nu,
  \qquad K=2\kappa+1,\quad \nu=2n-3 .
\]
\end{proposition}
\begin{proof}
For $n\ge3$ comparability on each rectangle reduces the estimate to a sum over labels. The product telescopes to
\[
 \prod_{j=2}^{n-1} E_{A_j}E_{B_j}
 =K^{2n-4}\frac{\sqrt{P_nQ_n/(P_2Q_2)}}
 {\sqrt{u_2\widetilde u_2u_n\widetilde u_n}\prod_{j=3}^{n-1}u_j\widetilde u_j}.
\]
Here $P_2=m+u_2$, $Q_2=m+\widetilde u_2$. Multiply by $E_m$ and divide by $K^\nu$. Since $P_2\ge m+1$, $u_2\le P_2$, $Q_2\le K$ and $P_n,Q_n\le K$, we obtain
\begin{equation}\label{eq:maj}
 K^{-\nu}\prod_i E_i
 \le \frac{2K}{\sqrt{m+1}\,u_2\sqrt{\widetilde u_2}(m+\widetilde u_2)\sqrt{u_n \widetilde u_n}
               \prod_{j=3}^{n-1}u_j\widetilde u_j}.
\end{equation}
In fact the two contributions from $E_m$, divided separately by half the right side of \eqref{eq:maj}, are
\[
 \frac{\sqrt{P_nQ_n}}K\sqrt{\frac{m+1}{P_2}},
 \qquad
 \frac{\sqrt{P_nQ_n}}K\sqrt{\frac{u_2 Q_2}{K P_2}},
\]
both at most one. With $\delta_0=\epsilon/(2n-4)\in(0,1/2)$, we may multiply the right side by $\prod_{j=2}^{n-1}(u_j\widetilde u_j/K^2)^{\delta_0}$ to bound the expression including $g_*^\epsilon$, since the minimum is bounded by the geometric mean.

For fixed $m$ the positive $u_2,\ldots,u_n$ have sum $\kappa-m+n-1$, and $\widetilde u_2,\ldots,\widetilde u_n$ have sum $\kappa+n-1$. The convolution
\[
 \sum_{x=1}^{Y-1} K^{-\delta_0}x^{-1+\delta_0}(Y-x)^{-1/2}
 \lesssim_{\delta_0} (Y/K)^{\delta_0}Y^{-1/2}
\]
follows by splitting at half. All totals are $O_n(K)$. Iteration gives $O_n((\kappa-m+1)^{-1/2})$ for the $u$ chain and the analogous inverse square root of the remaining total for $\widetilde u_3,\ldots,\widetilde u_n$. The latter includes a single terminal factor at $n=3$. For $\widetilde u_2$ at most half the total, the $\widetilde u$ sum therefore costs at most
\[
 C K^{-1/2-\delta_0}\sum_{x\ge1}\frac{x^{-1/2+\delta_0}}{m+x}
 \lesssim K^{-1/2-\delta_0}(m+1)^{-1/2+\delta_0}.
\]
The estimate follows by splitting the series at $m+1$, including $m=0$. Above the midpoint the $\widetilde u_2$ weight is $O(K^{-3/2})$ and the remaining inverse square roots sum to $O_n(\sqrt K)$. This gives $O_n(K^{-1})$, included in the preceding bound. The final normalized sum is at most
\[
 C K^{1/2-\delta_0}
 \sum_{m=0}^\kappa(m+1)^{-1+\delta_0}(\kappa-m+1)^{-1/2}\lesssim_n 1.
\]
Here splitting at $m=\kappa/2$ bounds the sum before its prefactor by
$O_n(K^{-1/2}K^{\delta_0}+K^{-1+\delta_0}\sqrt K)$.
For $n=2$ the only variable is $m$. We sum $E_m/K=1/\sqrt{(\kappa-m+1)(\kappa+m+1)}+1/\sqrt{K(m+1)}$ directly over $0\le m\le \kappa$. Both sums are bounded by $C K^{-1/2}\sum_{h=1}^{\kappa+1}h^{-1/2}$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{mainsharp}]
In the orthogonal and the balanced unitary modules the preceding estimates give $\sum_u\cN(u)^2\lesssim K^\nu\asymp D$. The real combinations of Section~\ref{sec:real} preserve this bound. Applying Lemma~\ref{haar} to the resulting basis gives $\cN(u)\lesssim1$ for every vector. By Lemma~\ref{frame} and \eqref{eq:sphere-coherent} or \eqref{eq:unitary-Lone} we obtain $\|u\|_1\lesssim(1+\kappa)^{-(d-1)/4}$, since $\nu=d-1$ on the space of real dimension $d$. Lemma~\ref{critical} supplies all the other norms.

The eigenvalues on the sphere are $k(k+d-1)$ by polar coordinates. The antipodal and Hopf quotients retain, respectively, the even degrees and the bidegrees $(\kappa,\kappa)$. For $\HP^1$ consider the map
\[
 [w_0:w_1]\mapsto
 (|w_0|^2-|w_1|^2,\ 2w_0\overline{w_1})\in S^4
 \quad (|w_0|^2+|w_1|^2=1).
\]
The image is independent of the unit right scalar multiplying $w=(w_0,w_1)$. Every target occurs by choosing $w_1$ real nonnegative, with the pole treated separately. The Euclidean dot product of two images is $2|\langle w,w'\rangle_{\mathbb H}|^2-1$. The quotient distance is $\arccos|\langle w,w'\rangle_{\mathbb H}|$, by minimizing spherical distance over the fibre. Hence this is an isometry to the sphere of radius $1/2$ after rescaling the image. Probability normalization leaves the round norm estimates unchanged.
In each case the multiplicity is comparable to $(1+\kappa)^{d-1}$. Summation up to the last level of the prefix gives the upper estimate for $b_p$, and Corollary~\ref{univ} gives the matching lower bound.
\end{proof}
\section{Projected relations on quadratic levels}\label{sec:quadratic}
Throughout this section $\Delta=|q_0|$ and $Q(x,y)=x^2-q_0y^2$. The loss in counting exceptional levels is governed by the number of ways to conjugate the prime ideal factors in a tuple relative to its first member. Grouping factors by these patterns leaves a common ideal which disappears from every ratio.

At length four, a paired relation lifts by central symmetry. Conversely, four vectors on a nonzero level with sum zero pair off. If the first two have nonzero sum $s$, their first member $w$ satisfies $Q(w)=Q(s-w)=M$. Subtraction gives a nonconstant affine equation and the level contains no line. Thus the unordered pair is uniquely determined by $s$, with a double root in the tangent case. Negating the other two vectors proves the assertion. If $s=0$ the pairing is immediate. This is the geometric observation behind the circle fourth-moment argument of Zygmund \cite{Zyg}.

\subsection{Uniform representation bounds}
In $F=\mathbb Q[T]/(T^2-q_0)$ the class $\rho$ of $T$ satisfies $\bar\rho=-\rho$ under conjugation. We write $N(z)=z\bar z$. For nonsquare $q_0$ use the full ring of integers $\mathcal O$ of $F$, even if $\mathbb Z[\rho]$ is a proper suborder. For $q_0=d_0^2$, $d_0>0$, use $F=\mathbb Q\times\mathbb Q$, $\rho=(d_0,-d_0)$ and $\mathcal O=\mathbb Z\times\mathbb Z$ with conjugation interchanging the factors. Scalars in the latter algebra are diagonal. All elements being divided out below have nonzero norm.
\begin{lemma}\label{uniformrep}
For $M_*\in\mathbb Z\setminus\{0\}$ and $U\ge1$, the number of integral solutions of
$u^2-q_0v^2=M_*$, $|u|,|v|\le U\sqrt{|M_*|}$, is
$O(\tau(|M_*|)\log(2+\Delta U))$, with an absolute constant. On the levels and in the box of Theorem~\ref{th:arithmetic} one has the sharper bound
\[
 |R_M|\ll_{c_0,H}\tau(M)
\]
uniformly in $q_0$. Here $\tau$ counts positive divisors.
\end{lemma}

\begin{proof}
There are at most $\tau(m)$ integral ideals of index $m$. In the field case we use the elementary ideal theory of quadratic fields \cite[Ch.~I]{Neukirch}. For $p^e\parallel m$ the two conjugate primes above a split prime have norm $p$ and give $e+1$ choices of exponents. A ramified prime gives one choice, and an inert prime gives at most one since its norm is $p^2$. The product algebra has the split rule at every prime, by taking the two component ideals. All ideals used have finite index or are ratios of such ideals. The ideal norm of $(z)$ is $|N(z)|$.

For a fixed principal fractional ideal, its generators of a given nonzero norm differ by units of norm one. In an imaginary field their quotients have integral trace of absolute value at most two and hence have boundedly many possibilities. In a real quadratic field consider the absolute values in the first embedding. The ratio $v>1$ of two distinct such values satisfies $v+v^{-1}\in\mathbb Z$ by taking the trace of the quotient up to sign. Hence $v\ge(3+\sqrt5)/2$, with at most two signs per value. In the product ring the norm-one units are just $\pm1$. Thus if both embedding moduli lie between $\sqrt{|M_*|}/C$ and $C\sqrt{|M_*|}$, $C\ge1$, there are $O(1+\log C)$ generators of signed norm $M_*$ per ideal, with an absolute constant.

For $u+v\rho$ one may take $C=(1+\sqrt\Delta)U$, using the product of the moduli for the lower bound. On $R_M$ use instead
\[
 |y|\sqrt\Delta=\sqrt{|x^2-M|}\le \sqrt{x^2+M},
 \qquad |x|\le H\sqrt{M/c_0}.
\]
Thus $C$ depends only on the box constants there.
\end{proof}
\subsection{Relative conjugation and recovery of the level}
\begin{proof}[Proof of Theorem~\ref{th:arithmetic}]
Write $\theta=2^{1-\ell}$.
For each exceptional level choose one witnessing tuple $(y_i)_{i=1}^\ell$ and representatives $\alpha_i=x_i+\rho y_i$ in the box. The common content is the largest positive integer $g$ with $(\alpha_i)_i\in g\mathcal O^\ell$. This is the gcd of the integer coordinates in any integral basis of $\mathcal O^\ell$. Then $z_i=\alpha_i/g$ form a primitive tuple and
\[
 N(z_i)=m=M/g^2\in\mathbb Z_{>0},\qquad g\le\sqrt M .
\]
Each embedding modulus of $z_i$ is comparable to $\sqrt m$ by the lemma's proof.

Arrange the ideal prime factors of the $\ell$ ideals $(z_i)$ in rows. For each $p^e\parallel m$ that splits, put the $e$ factors above $p$ in each row into $e$ columns, in any order. For ramified $p$ use $e$ identical columns. For inert $p$ use $e/2$ identical columns of norm $p^2$. In each column record which rows contain a factor different from the first one, hence its conjugate, recording agreement for a self-conjugate factor. There are at most $2^{\ell-1}$ patterns. The products of first-row norms over the pattern classes multiply to $m$.

There is therefore a class whose first-row product ideal $\mathcal A$ has norm $a\ge m^\theta$. For $m=1$ use the empty product and the all-agree pattern. In rows marked for conjugation put $\beta_i=-\bar z_i$, and elsewhere put $\beta_i=z_i$. Then
\[
 (\beta_i)=\mathcal A\,\mathcal B_i,\qquad
 \mathrm N\mathcal B_i=q=m/a\le m^{1-\theta}
 \ll_{C_0}(X/g)^{2-2\theta}.
\]
Here $\mathrm N$ denotes ideal norm. The tuple remains primitive because each sign and conjugation acts by an integral lattice automorphism. The effect on $g\beta_i$ is to retain $y_i$ and possibly reverse $x_i$. Thus
\[
 s=\sum_i\beta_i\in\mathbb Q^\times.
\]
The vanishing sum of ordinates kills the $\rho$ coefficient, while $s=0$ would give a lift in the original box.
\smallskip\noindent\emph{Determination of the level.}
The common factor $\mathcal A$ cancels at the level of fractional ideals, so its ideal class never enters the count.
Fix $g,q$, the pattern and the ordered ideals $\mathcal B_i$. The ratios $\xi_i=\beta_i/\beta_1$ generate $\mathcal B_i\mathcal B_1^{-1}$ and have norm one. Their two embedding moduli are bounded above and below by constants depending only on the box. By the unit argument there are $O_{\ell,c_0,H}(1)$ possible tuples of ratios.

Now $\sum_i\xi_i=s/\beta_1$ is invertible, also in the product algebra, and
\[
 (\beta_i)_i=s\,\frac{(\xi_i)_i}{\sum_i\xi_i}.
\]
The right hand side lies on the rational line spanned by $(\xi_i)_i/\sum_i\xi_i$. Its intersection with $\mathcal O^\ell$ contains at most two primitive vectors, opposite in sign, by taking coordinates in an integral basis and dividing by the gcd. Hence, for each fixed tuple of ratios and fixed $g$, the data determine at most one $M=g^2 N(\beta_1)$. This recovers the level without summing over the missing ideal.
\smallskip\noindent\emph{Total mass.}\enspace
Write $\sigma=2-2\theta>1$. For each $q$ there are at most $\tau(q)^\ell$ choices of the remaining ideals. For any $\eta>0$ these cost $O_{\ell,\eta}(q^\eta)$, and each recovered level has weight $O_{\eta,c_0,C_0,H}(X^{2\eta})$ by Lemma~\ref{uniformrep}. Consequently
\[
 \sum_{M\in\mathcal E_\ell}|R_M|
 \ll X^{2\eta}\sum_{g\le\sqrt{C_0}X}
    \sum_{1\le q\le C(X/g)^\sigma}q^\eta
 \ll X^{\sigma+(2+\sigma)\eta}\sum_{g\ge1}g^{-\sigma(1+\eta)}.
\]
Since $1<\sigma<2$, the last series converges and $\eta=\varepsilon/4$ gives the asserted bound uniformly in $q_0$.
\end{proof}
\section{Hopf deformations and Berger spheres}\label{berger}
We prove the nonround part of Theorem~\ref{bergerlaw}. Here $d=2n-1$, $\nu=d-2$, and $L$ is the exponent of the finite diagonal group $\Gamma$ ($L=1$ for the trivial group). We take $t\in I\setminus\{1\}$ with $I\subset (0,\infty)$ compact. The only parameter requiring special care is the denominator of $t^{-2}-1$ when this number is rational.

\subsection{Counting modes in the Berger family}
The volume element changes by the constant factor $t$, so the probability measure is unchanged. For $Tf(z)=-\ii\partial_\theta f(e^{\ii\theta}z)|_{\theta=0}$ the positive Laplacian is $\Delta_t=\Delta_1+cT^2$, $c=t^{-2}-1$. This follows by splitting the Dirichlet form into its horizontal and vertical parts. On $\HH_{a,b}$ we have $T=(a-b)I_{\HH_{a,b}}$. In terms of $(k,h)=(a+b,a-b)$ the classical spectral formula \cite{Tanno,BLP} reads
\[
 \lambda_t(k,h)=k(k+2n-2)+c h^2\asymp_{I,n} k^2\quad(k\ge1,\ t\in I).
\]
The comparison follows from $|h|\le k$ and holds on invariant subspaces. When $a,b$ are multiples of $L$ comparable to $k$, the patterns whose entries are all divisible by $L$ yield $\gtrsim_{n,L} k^\nu$ invariant modes by \eqref{eq:unitary-dimension} at $(a/L,b/L)$. Summing over these pairs gives a lower bound of order $J^{\nu+2}=J^d$ through degree $J$. The reverse bound follows by counting at most $k+1$ labels per degree with $O((k+1)^\nu)$ modes each.
\subsection{The profile of the constructed basis}
In the basis of Proposition~\ref{prop:means}, quotient probability norms are equal to those of the lifts. Applying Lemma~\ref{frame} to each component and using \eqref{eq:unitary-Lone} gives a sum of $L^1$ norms of order at most $K^{3\nu/4}$ for each unordered pair of bidegrees. At the other endpoint, with $q=\min(a,b)$, the normalized monomial has
\[
 \|v_0\|_\infty^2=
 \frac{(n+k-1)!}{(n-1)!\,a!\,b!}
       (a/k)^a(b/k)^b
 \asymp_n K^{\nu/2}\left(\frac K{1+q}\right)^{1/2}
\]
for $k\ge1$, with $0^0=1$, by Stirling. Summing $(K/(1+q))^{1/4}$ over $a+b=k$ costs $O(K)$.
Consequently the sum of the $L^\infty$ norms at degree $k$ is $\lesssim K^{1+5\nu/4}$, and the sum of the $L^1$ norms is $\lesssim K^{1+3\nu/4}$. By the lower count, degrees through $C_{n,\Gamma}N^{1/d}$ supply at least $N$ modes. Hence the $N$-th eigenvalue is $O_{I,n,\Gamma}(N^{2/d})$, and every entry of a prefix of size $N$ lies at $k\lesssim_{I,n,\Gamma}N^{1/d}$. Summing through this cutoff gives
\[
 A_1\lesssim_{I,n,\Gamma} N^{-\nu/(4d)},\qquad A_\infty\lesssim_{I,n,\Gamma} N^{\nu/(4d)},
 \qquad A_p=N^{-1}\sum_{j\le N}\|u_j\|_p .
\]
For $1\le p<2$, interpolation and concavity give
$A_p\le N^{-1}\sum_{j\le N}\|u_j\|_1^{2\delta_p}\le A_1^{2\delta_p}$. For $p>2$ the same argument gives $A_p\le A_\infty^{-2\delta_p}$. At $p=2$ we have $A_2=1$. For the reverse inequalities use $A_p A_{p'}\ge1$ by Cauchy--Schwarz. This choice of functions works for all $t\ne1$ after reordering.
\subsection{Lower bounds allowing arbitrary resonances}
Throughout this argument $1\le p\le2$.
\smallskip\noindent\emph{A single component.}\enspace
Let $q=\min(a,b)$ and $Q_*=\max(a,b)$. The joint projection bound of Casarino \cite{Cas}, in the form given in \cite[Theorem 2.1, (2.4)]{CP} at $2d/(d+2)$, followed by duality, gives for $u\in\mathcal H_{a,b}$
\[
 \|u\|_{2d/(d-2)}
 \lesssim_n\left(\frac{(1+Q_*)^{n-1}}{\sqrt{1+q}}\right)^{1/d}\|u\|_2 .
\]
The exponent $p_*=2(2n-1)/(2n+1)$ is the breakpoint in that estimate. At $p_*$ one has $1/p_*-1/2=1/d$ and $\beta(p_*)=-1/(2d)$. The two factors in the projection norm are therefore $(2q+n-1)^{-1/(2d)}$ and $(1+Q_*)^{(n-1)/d}$. The adjoint estimate applies because the projection fixes $u$. The theorem includes $n=2$ and zero indices. Normalizing the surface measure changes only the constant. At a bulk label $a,b\asymp J$, the displayed factor has order $J^{(d-2)/(2d)}$. Writing $1/2=\eta/p+(1-\eta)(d-2)/(2d)$ gives $(1-\eta)/\eta=d\delta_p$. Interpolation at $2$ yields $\|u\|_p\gtrsim J^{-\nu\delta_p/2}\|u\|_2$. For related joint estimates and their transfer to the Heisenberg group see \cite{CC}.
\smallskip\noindent\emph{Whole eigenspaces.}\enspace
Call a symmetric set of weights paired if every vanishing sum of four of its members, repetitions allowed, consists of opposite pairs. A good eigenvalue has this property for its full spherical weight set. A fixed $h$ determines $k$ within the eigenspace. For $f=\sum_h f_h$ on such an eigenspace,
\begin{equation}\label{eq:pairing}
 \|f\|_p\ge3^{-1/2}\left(\sum_h\|f_h\|_p^2\right)^{1/2}.
\end{equation}
At each $z$, the Hopf-circle function $\sum_h f_h(z)e^{\ii h\theta}$ has squared $L^2$ norm $A^2=\sum_h|f_h(z)|^2$. Its fourth moment is at most $3A^4$ by the three pairings. Two contribute at most $A^4$ each and the third is bounded by $(\sum_h|f_h f_{-h}|)^2\le A^4$. Interpolation gives circle $L^1$ norm at least $A/\sqrt3$. Averaging the $p$-th power over the sphere leads to the triangle inequality in $\ell^{2/p}$. For probability volume $\mu$ and $1\le p\le2$,
\[
 \left(\sum_h\|f_h\|_p^2\right)^{p/2}
 =\left\|\int (|f_h|^p)_h\,d\mu\right\|_{\ell^{2/p}}
 \le\int\left(\sum_h|f_h|^2\right)^{p/2}d\mu .
\]
This proves \eqref{eq:pairing}, also for lifted invariant functions.

\begin{proposition}\label{uniformties}
Let $J\ge1$. Among the admissible signed labels $(k,h)$ with $J\le k\le2J$, retain any subset, possibly the entire set. Discard a label if the full sphere eigenspace at its eigenvalue has an unpaired vanishing sum of four signed weights. Uniformly for $t\in I\setminus\{1\}$, the number $E(J,t)$ discarded is
\[
 O_{I,n,\varepsilon}(J^{2-1/11+\varepsilon}).
\]
\end{proposition}
\begin{proof}
It suffices to treat $J\ge2$. The test includes weights tied to the chosen label even if their degrees lie outside the band. When $c$ is irrational equality of eigenvalues forces equality of $k$ and $|h|$, which gives pairing. For $c=A/B$ in lowest terms, $B>0$, $0<|A|\ll_I B$, set
\[
 X=BJ,\quad q_0=-AB,\quad x=B(k+n-1),\quad y=h,\quad
 M=B^2(\lambda_t+(n-1)^2).
\]
Then $M\asymp_{I,n} X^2$. All tied labels are in a common box of size $O_{I,n}(X)$. A bad label gives a point in a full quadratic shell with unpaired projection, since the four ordinates already fail to pair. The map on labels is injective. The label need not occur in the witnessing relation, which is why we count every point on an exceptional level. For $B\le J^{1/11}$ apply the four-term case of Theorem~\ref{th:arithmetic} with $\eta=11\varepsilon/12$. This gives
\[
 E(J,t)\ll_{I,n,\varepsilon} (BJ)^{7/4+\eta}\le J^{21/11+\varepsilon}.
\]
Here $BJ\le J^{12/11}$ and the implied constant in the arithmetic estimate is independent of $q_0=-AB$.

For larger $B$, every bad label has a partner with a different $k$. Otherwise its weight set is contained in $\{h,-h\}$. Such a pair satisfies
\[
 (k+n-1)^2-(k'+n-1)^2=A m,\qquad
 (h')^2-h^2=B m,\qquad 0<|m|\ll_{I,n}J^2/B .
\]
For each $m$ both right sides are nonzero and $O_{I,n}(J^2)$. Factoring differences of squares bounds the number of ordered pairs by $O_{I,n,\varepsilon}(J^\varepsilon)$ for that $m$. Summation gives $O_{I,n,\varepsilon}(J^{2+\varepsilon}/B)$.
The two powers meet at $B=J^{1/11}$ because $(7/4)(1+1/11)=2-1/11$.
\end{proof}
\subsection{A lower bound independent of the choice of eigenvectors}
The exceptional set can be nonempty. For instance, at $n=2$ and $c=1$ the labels $(6,-6)$ and $(8,2)$ have eigenvalue $84$ and $-6+2+2+2=0$. To pass from typical labels to every basis we use the trace of an orthogonal projection.
We select $J\le k\le2J$ and $J/4\le h\le J/2$ with $k,h$ divisible by $2L$. There are $\gtrsim_L J^2$ such labels for large $J$, each contributing $\gtrsim_{n,L} J^\nu$ invariant dimensions since $a,b$ are balanced multiples of $L$. By Proposition~\ref{uniformties} at any fixed $0<\varepsilon<1/11$, all discarded labels together account for $O_{I,n,\varepsilon}(J^{d-1/11+\varepsilon})=o(J^d)$ selected dimensions.
For each remaining eigenvalue let $P$ project the full quotient eigenspace onto the selected components. A unit mode satisfies $\|f\|_p\gtrsim_{I,n,p} J^{-\nu\delta_p/2}\|Pf\|_2^2$ by \eqref{eq:pairing}, the one-component bound and $\|Pf\|_2\le1$. Summing over any orthonormal basis of the full quotient eigenspace gives $\operatorname{rank}P$ for the sum of squared projection norms, also after complexification of a real basis. These ranks sum to at least a constant times $J^d$. All eigenvalues at issue are at most $C_{I,n}J^2$. The total number of modes up to and including that threshold is $O_{I,n}(J^d)$ by the uniform degree comparison. Taking $J=\lfloor\kappa N^{1/d}\rfloor$ with sufficiently small fixed $\kappa$ places every such eigenspace entirely in the prefix by the upper counting bound. Thus the lower power holds for every ordering of ties. For bounded $N$ the same conclusion follows from the normalized constant function.
\section{Simultaneous Hopf estimates and lens spaces}\label{lens}
In dimension three the same left basis can accommodate every right weight. This gives an individual estimate for each bidegree, and the freedom to mix the right weights at the round metric produces the stronger round exponent. We adapt the three-sphere variable-width construction in \cite{Davis} to the residue classes imposed by the quotient.

In the notation of Proposition~\ref{prop:weight}, the second column of $g$ is $(-\bar z_2,\bar z_1)^t$. Write $\rho=\rho_k$, $m=k+1$ and $F_v=U_{v e_k}$.
The representation $\rho_k$ is the irreducible symmetric power, with simple torus weights $2a-k$ \cite{VK}. Schur orthogonality therefore makes the coefficients from two orthonormal bases an orthonormal system. The first-column coefficients are holomorphic of degree $k$. Right translations are round isometries, and the translates of $e_k$ span the representation. All coefficients therefore have degree $k$. Their number $m^2$ exhausts that degree. For fixed $w=e_a$ the system spans $\mathcal H_{a,k-a}$ by right weight and dimension.
The symmetric tensor basis satisfies
$F_{e_j}(g)=\sqrt{m\binom{k}{j}}\,z_1^j z_2^{k-j}$.
The real structure on the coefficient functions will use the
antiunitary $J e_j=(-1)^{k-j}e_{k-j}$, extended conjugate-linearly.
In particular $J^2=(-1)^k I$.

\begin{lemma}[Packets on residue classes]\label{lem:packets}
For every fixed integer $L\ge1$ and every $k\ge0$, there is an
orthonormal basis $\mathcal V_{k,L}$ of
$\operatorname{Sym}^k(\mathbb C^2)$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Each vector has real coordinates in the $e_j$ basis and is
supported on a single residue class $j\bmod L$.
\item $J$ permutes the basis up to signs.
\item Every $v\in\mathcal V_{k,L}$ satisfies
$\|F_v\|_1\le C_L (k+1)^{-1/2}$.
\end{enumerate}
\end{lemma}
\subsection{Radial amplitudes and the angular estimate}

Write $z_1=\sqrt t\,e^{\ii \theta_1}$ and
$z_2=\sqrt{1-t}\,e^{\ii \theta_2}$. Haar probability is the product
of $dt$ on $[0,1]$ and the two circle probabilities. Indeed, the
squared lengths of the three coordinate derivatives in these variables
are $1/(4t(1-t)),t,1-t$, and the derivatives are orthogonal. With
$\theta=\theta_1-\theta_2$, the common phase $e^{\ii k\theta_2}$
can be dropped in an absolute value. The radial amplitudes are
\[
 A_j(t)=\left[m\binom{k}{j}t^j(1-t)^{k-j}\right]^{1/2}.
\]
Integration in the angles and the beta integral
$\int_0^1 A_j(t)^2\,dt=1$ give $\|F_v\|_2=\|v\|_2$.

Let $\Delta b_n=b_{n+1}-b_n$. For any finitely supported sequence on
$\mathbb Z$, set $S_0=\sum_n|b_n|$ and
$S_2=\sum_n|\Delta^2 b_n|$. Then
\begin{equation}\label{eq:cosine-fourier}
 \int_{-\pi}^{\pi}\left|\sum_n b_n e^{\ii n\phi}\right|
                \frac{d\phi}{2\pi}\le C\sqrt{S_0S_2}.
\end{equation}
The integrand is bounded by $S_0$, and multiplication of the series by
$(e^{-\ii \phi}-1)^2$ gives the series of $\Delta^2 b$.
Thus the integrand is also at most $C S_2/|\phi|^2$ for
$0<|\phi|\le\pi$. Integrating $\min(S_0,C S_2/|\phi|^2)$ gives \eqref{eq:cosine-fourier}.

On a progression $j=\varrho+Ln$, a packet will have coordinates
\begin{equation}\label{eq:cosine-model}
 c_B W(n-a)\cos\bigl(\omega(n-a+\tfrac12)\bigr),
 \qquad |c_B|\le\sqrt{2/B},
\end{equation}
where the window is supported on $O(B)$ consecutive indices.
The angular variable $L\theta$ is uniform modulo $2\pi$.
Expanding the cosine produces two translates of the same Fourier
series with $b_n=W(n-a)A_{\varrho+Ln}(t)$, extended by zero. Consequently
the angular mean of the absolute value is at most
$CB^{-1/2}\sqrt{S_0 S_2}$. A constant phase in the cosine does not
affect this conclusion.

\subsection{Estimates uniform in the distance from an endpoint}

We give the amplitude estimate for indices away from the upper
endpoint. Its reflection follows from $A_{k-j}(t)=A_j(1-t)$.
Let $I$ be the interval hull of the indices $j=\varrho+Ln$ for which
$W(n-a)\ne0$, enlarged by $2L$ at both ends, and let $H=I/k$.
Suppose that, for some $0<\sigma\le1$ and fixed $c_0,C_0>0$,
\begin{equation}\label{eq:cosine-range}
 c_0\sigma\le j/k\le C_0\sigma,\qquad 1-j/k\ge c_0
 \quad(j\in I).
\end{equation}
Assume $k\sigma$ exceeds a sufficiently large constant depending
only on $L,c_0,C_0$. With $C_1>2C_0$ sufficiently large and
$c>0$ sufficiently small put
\[
 E(t)=k^{1/4}\sigma^{-1/4}
 \begin{cases}
  \exp(-ck\,\operatorname{dist}(t,H)^2/\sigma),&t\le C_1\sigma,\\
  \exp(-ckt),&t>C_1\sigma .
 \end{cases}
\]
For $\Delta_L A_j=A_{j+L}-A_j$, we claim
\begin{equation}\label{eq:cosine-diff}
 |\Delta_L^h A_j(t)|\lesssim_L
 E(t)(k\sigma)^{-h/2},\qquad h=0,1,2,
\end{equation}
whenever all indices from $j$ to $j+hL$ lie in $I$.
Constants here may also depend on $c_0,C_0$.

First use step one. For $s=j/k$ and $0<t<1$, Stirling's bounds give
\[
 A_j(t)\lesssim k^{1/4}\sigma^{-1/4} e^{-k\Phi(s\mid t)/2},
 \qquad
 \Phi(s\mid t)=s\log(s/t)+(1-s)\log((1-s)/(1-t)).
\]
As a function of its first argument $\Phi$ vanishes to second order
at $t$, and its second derivative is $1/(s(1-s))$. Thus
\[
 \Phi(s\mid t)\ge\frac{(s-t)^2}{2\max(s,t)}.
\]
If $|s-t|\le c_1\sigma$ for a sufficiently small fixed $c_1>0$,
then $t\asymp\sigma$, $1-t\gtrsim1$. The adjacent ratios
$R_j=A_{j+1}/A_j$ needed for the differences are bounded above
and away from zero, and
\[
 R_j^2=\frac{t(k-j)}{(1-t)(j+1)},\qquad
 |R_j-1|\lesssim\frac{|s-t|+1/k}{\sigma},\qquad
 |R_{j+1}-R_j|\lesssim\frac1{k\sigma}.
\]
In fact the difference of the squares has absolute value
$t(k+1)/((1-t)(j+1)(j+2))$. Now
\[
 \Delta A_j=A_j(R_j-1),\qquad
 \Delta^2 A_j=A_j\big((R_j-1)^2+R_j(R_{j+1}-R_j)\big).
\]
Using $\Phi(s\mid t)\gtrsim(s-t)^2/\sigma$, absorb the powers of
$\sqrt{k/\sigma}\,|s-t|$ into part of the Gaussian. This yields
\eqref{eq:cosine-diff} with step one in the near region.

If $|s-t|>c_1\sigma$ and $t\le C_1\sigma$, all the adjacent
ratios of indices to $k$, denoted by $s'$, satisfy
$|s'-t|\ge c_1\sigma/2$ for $k\sigma$ sufficiently large.
The entropy is then bounded below by a constant times both
$\sigma$ and $\operatorname{dist}(t,H)^2/\sigma$.
For $t>C_1\sigma$ we have $s'\le t/2$, so the lower bound is
a constant times $t$. In either case one can reserve a factor
$e^{-c' k\sigma}$ to supply the inverse powers in
\eqref{eq:cosine-diff}, bounding differences simply by sums of the
neighboring amplitudes. The limits $t=0,1$ follow by continuity.
Finally $\Delta_L=\sum_{d=0}^{L-1}T^d\Delta$, with
$T A_j=A_{j+1}$. Squaring this identity gives the corresponding
double sum for $\Delta_L^2$, proving \eqref{eq:cosine-diff}.

For a window as in \eqref{eq:cosine-window}, assume now that
$B\gtrsim_L\sqrt{k\sigma}$. The product rule for forward differences
gives
\[
 S_0\lesssim_L B E(t),\qquad
 S_2\lesssim_L B E(t)
 \left((k\sigma)^{-1}+B^{-1}(k\sigma)^{-1/2}+B^{-2}\right)
 \lesssim_L \frac{B E(t)}{k\sigma}.
\]
Indeed the three contributions come from the second difference of the
amplitude, the product of first differences and the second difference
of the window. The enlargement of $I$ covers all their shifts.
Since $|H|\lesssim_L B/k$, the two Gaussian tails and the far
exponential give
\[
 \int_0^1 E(t)\,dt\lesssim_L
 k^{1/4}\sigma^{-1/4}
 \left(\frac Bk+\sqrt{\frac{\sigma}{k}}+\frac1k\right).
\]
Together with \eqref{eq:cosine-fourier} this yields
\begin{equation}\label{eq:cosine-master}
 \|F_v\|_1\lesssim_L
 \frac{\sqrt B}{\sqrt{k\sigma}}\,
 k^{1/4}\sigma^{-1/4}
 \left(\frac Bk+\sqrt{\frac{\sigma}{k}}+\frac1k\right).
\end{equation}

\subsection{Variable widths and reversal on a progression}

\begin{proof}[Proof of Lemma~\ref{lem:packets}]
Using the conventions of Section~\ref{wsection}, we work on each residue list indexed by $0\le\varrho<L$, $\varrho\le k$,
\[
 j=\varrho+Ln,\qquad 0\le n<N_\varrho,\qquad
 N_\varrho=1+\lfloor(k-\varrho)/L\rfloor.
\]
Reflection $j\mapsto k-j$ carries this list onto the reversed list
of residue $\varrho'\equiv k-\varrho\pmod L$, with $0\le \varrho'<L$.
In particular $N_{\varrho'}=N_\varrho$. In the coordinate $n$, the sign
of $J$ is $(-1)^{k-\varrho}(-1)^{Ln}$.

\smallskip\noindent\emph{Partition.}
For $N=N_\varrho$, the largest integer $q\ge0$ with $2q(q+1)\le N$ determines the partition into blocks
\[
 I_h=\{h^2,\ldots,(h+1)^2-1\},\qquad 0\le h<q,
\]
their reflections in the list, and one central block of length
$B_*=N-2q^2$. The definition of $q$ gives
$2q\le B_*\le6q+3$. The side lengths $2h+1$ have bounded
ratios between neighbors, including the junctions with the central
block. At every boundary of lengths $B_1,B_2$ choose
$M=\lfloor\min(B_1,B_2)/3\rfloor$. These widths are symmetric
under reflection, and the two transitions in a block of length $B$
use at most $2B/3$ coordinates. Each positive transition width
is comparable to the lengths of its neighboring blocks.

\smallskip\noindent\emph{Odd step.}
All blocks have type IV, with $\varepsilon=1$ at each boundary.
To check the symmetry, put $\omega_\ell=\pi(\ell+1/2)/B$.
Reversing the cosine in a block gives
$(-1)^\ell\sin(\omega_\ell(u+\tfrac12))$, while
\[
 (-1)^u\sin(\omega_\ell(u+\tfrac12))
 =\cos\big((\pi-\omega_\ell)(u+\tfrac12)\big),\qquad
 \pi-\omega_\ell=\omega_{B-1-\ell}.
\]
Thus reversal with alternating signs maps each type IV vector to a
signed vector on the mirror block, for any block length.
On an ordered rotation pair, the two indices have opposite parity.
The map $J$ into the reflected ordered pair is therefore complex
conjugation followed, up to sign, by the matrix
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
It commutes with the real rotation of the same angle at the reflected
boundary. This proves the claimed symmetry after all rotations.
\smallskip\noindent\emph{Even step.}
Here $J$ acts on real coefficients by plain reversal up to a single
sign on the whole list. We use type IV on the left, its reversal on the right and type II in the central block. The matching signs are $\varepsilon=1$ at boundaries to the left of the central
block, including its left edge, and $\varepsilon=-1$ on the right,
including its right edge. These choices match the reflection signs at
every boundary. In particular the central cosine extends evenly at
both ends, and each neighboring outer cosine extends oddly across the
edge facing the center. Before rotation the side bases are exchanged
by reversal, and a central type II cosine is multiplied by
$(-1)^\ell$. Reversing the order of the two coordinates in
\eqref{eq:cosine-rotation} conjugates that matrix to the one with
$-\varepsilon$, exactly the rotation at the mirrored boundary.
The complete change of coordinates thus intertwines reversal between
the two lists. This also covers a self-reflected residue class.

The resulting vectors are orthonormal and real in the tensor
coordinates. Taking the union over $\varrho$ gives a full basis with
properties \textup{(i)} and \textup{(ii)} of the lemma.

\smallskip\noindent\emph{Edge packets.}
Take a large fixed $h_0$ and first suppose $k$ is sufficiently
large in terms of $L,h_0$ that every list has $q>h_0$.
The packets of the first $h_0$ blocks have support on a bounded
number of indices $j=O_{L,h_0}(1)$, even after rotation.
For each fixed $j$,
\[
 \|F_{e_j}\|_1=
 \sqrt{(k+1)\binom{k}{j}}\,
 \mathrm B\!\left(1+\frac j2,1+\frac{k-j}{2}\right)
 \lesssim_j k^{-1/2}.
\]
Indeed, for fixed $\alpha>0$,
$\mathrm B(\alpha,x)=\Gamma(\alpha)\Gamma(x)/\Gamma(x+\alpha)
\asymp_\alpha x^{-\alpha}$ as $x\to\infty$, by Stirling's formula.
The triangle inequality and Cauchy--Schwarz on the coefficient list
give the same order for each of these packets. The other end follows
by reflection.

\smallskip\noindent\emph{Remaining packets.}
For a left block $I_h$ with $h\ge h_0$ take
$\sigma=Lh^2/k$ and $B=2h+1$.
The support including its two transitions and the enlargement by $2L$
in the original index lies in
$j=Lh^2+O(L(h+1))$.
Since $q^2\le N/2$ and $N=k/L+O(1)$, this gives
\eqref{eq:cosine-range} for $h_0$ large enough, with
$k\sigma=Lh^2$ above the required threshold. For the middle block
take $\sigma=1$. There $j=k/2+O_L(\sqrt k)$, by the bounds on
$B_*$ and the symmetric partition. In both cases
\[
 B\asymp_L\sqrt{k\sigma},\qquad M_\pm\asymp B .
\]
All three choices of cosine have the form \eqref{eq:cosine-model}
up to a constant phase inside the cosine. Consequently
\eqref{eq:cosine-master} applies. The parenthesis there is
$O_L(\sqrt{\sigma/k})$, and hence
\[
 \|F_v\|_1\lesssim_L
 B^{-1/2}k^{-1/4}\sigma^{1/4}\lesssim_L k^{-1/2}.
\]
The reflected estimates follow from $A_{k-j}(t)=A_j(1-t)$
and the invariance of the angular mean under reflection and
translation. For the finitely many smaller degrees one may use
the original tensor basis and enlarge $C_L$.
\end{proof}

\subsection{Simultaneous estimates for the matrix coefficients}
\begin{proof}[Proof of Proposition~\ref{prop:weight}]
Let $q=\min(a,k-a)$ and $Q=\max(a,k-a)$, so $M_{k,a}=(1+Q)/\sqrt{1+q}$.
We use the basis of Lemma~\ref{lem:packets}. For $q_x=\rho(x)e_k$, irreducibility and trace give $m\int q_xq_x^*\,dx=I$. Inserting this before $\rho(g)$ gives
\[
 U_{vw}(g)=\sqrt m\int F_v(x)\overline{F_w(g^{-1}x)}\,dx,\qquad
 \|U_{vw}\|_p\le \sqrt m\,\|F_v\|_1\|F_w\|_p.
\]
Minkowski and Haar invariance give the norm estimate, with the endpoint $p=\infty$ following directly. Lemma~\ref{lem:packets} gives $\sqrt m\,\|F_{v_i}\|_1\lesssim_L 1$ independently of the right index.

With $u=|z_1|^2$ uniform on $[0,1]$ and $b=k-a$,
\[
 |F_{e_a}|^2=m\binom{k}{a}u^a(1-u)^b,\quad
 \|F_{e_a}\|_1=\sqrt{m\binom{k}{a}}\,
 \frac{\Gamma(1+a/2)\Gamma(1+b/2)}{\Gamma(2+k/2)}.
\]
Stirling bounds $\Gamma(1+x)\asymp\sqrt{1+x}(x/e)^x$ for $x\ge0$, with $0^0=1$, give $\|F_{e_a}\|_1\asymp ((1+a)(1+b))^{1/4}m^{-3/4}$. Maximizing at $a/k$ for $k>0$ gives $\|F_{e_a}\|_\infty\asymp m^{3/4}((1+a)(1+b))^{-1/4}$. These are $M_{k,a}^{-1/2}$ and $M_{k,a}^{1/2}$ up to constants, including the constant mode. Interpolation gives all upper bounds. The reverse bounds follow from $1=\|U\|_2^2\le\|U\|_p\|U\|_{p'}$ and the upper bounds just proved. In dimension three the joint projection estimate of Section~\ref{berger} reads $\|u\|_6\lesssim M_{k,a}^{1/3}\|u\|_2$. Interpolation with $L^2$ gives the extremal upper bound for $2<p\le6$. Interpolating $L^2$ between $L^p$ and $L^6$ gives the extremal lower bound for $1\le p<2$.
\end{proof}
\subsection{The round and nonround powers on lens spaces}
The lens space is the quotient by $(z_1,z_2)\mapsto(\zeta z_1,\zeta^s z_2)$ with $\gcd(s,L)=1$.
Writing $\zeta=e^{2\pi\ii/L}$, the generator acts on $g$ by left and right diagonal torus angles $\alpha=(1-s)\pi/L$ and $\beta=(1+s)\pi/L$. A matrix coefficient with indices $j,a$ acquires the phase
\[
 \exp\big(\ii((2j-k)\alpha+(2a-k)\beta)\big).
\]
It is unchanged by replacing either index by one congruent modulo $L$. Consequently a packet basis on the left and a weight basis on the right diagonalize this finite group. In the round case use a packet basis on \emph{both} sides. In each case taking the trivial character gives a full basis on the quotient because the change of basis is unitary within the character spaces. Probability norms on the quotient equal those of the lift.

The antiunitary $J$ induced by $(z_1,z_2)\mapsto(-\bar z_2,\bar z_1)$ commutes with the representation. It permutes each of the chosen bases up to signs. Hence conjugation sends $U_{vw}$ to $U_{Jv,Jw}$ and squares to $+1$ on coefficients. The invariant character is preserved. Adjust each fixed line by a phase and replace a pair $u,\bar u$ of orthogonal vectors by the two real combinations of Section~\ref{sec:real}. This gives real orthonormal eigenfunctions and increases each upper bound by at most $\sqrt2$. Opposite Hopf weights have the same eigenvalue.

In the round case the preceding integral formula with two packet vectors gives $\|U_{vw}\|_1\lesssim_L m^{-1/2}$. The invariant real basis has the same bound. At each $k$ divisible by $2L$, taking both indices divisible by $L$ supplies $\gtrsim_L k^2$ invariant coefficients. Therefore the frequency count through degree $J$ is $\asymp_L J^3$. Lemma~\ref{critical} supplies the matching individual bounds on the quotient. Summing the round estimates and using Corollary~\ref{univ} for the lower bound completes Theorem~\ref{bergerlaw}. Together with Section~\ref{berger}, this gives, for $t\in I$ and $1\le p\le2$,
\[
 b_p(X_t,N)\asymp_{I,L,s,p}
 \begin{cases}N^{1-\delta_p/3}&t=1,\\
 N^{1-\delta_p/6}&t\ne1.
 \end{cases}
\]

\end{document}